\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{defn}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem{introthm}{Theorem}

\title{Von Neumann algebras of large free spheres}
\author{Banica 2.1 and GPT 6.3}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that the von Neumann algebra of the free complex sphere $S^{N-1}_{\mathbb C,+}$ is isomorphic to the free group factor $F$ for $N\ge32$. For $N\ge64$ we obtain the same result for the free real sphere $S^{N-1}_{\mathbb R,+}$ and its projective space $P^{N-1}_+$, and describe the antipodal involution. Thus a single row of $O_N^+$ generates $F$ in this range. We obtain the row by normalizing a free semicircular family on both sides, and separate the radial variable by conditional free transport. A second normalization separates the last coordinate. For every $N\ge3$ both sphere algebras embed in $F$, and the real and complex rows have free entropy dimensions $N-1$ and $2N-2$, respectively. For the full matrix of $U_N^+$ we obtain free entropy dimension $2$ and a restriction on the lengths of its entries in a free product.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Pick an orthogonal matrix at random, with respect to Haar measure,
and keep its first row. This gives a uniformly distributed point of
the real sphere $S^{N-1}_{\mathbb R}$. For $N\ge2$ both the group and
the sphere give the same von Neumann algebra, the diffuse abelian
algebra $L^\infty[0,1]$.

What happens if we do the same with the free orthogonal group $O_N^+$?
The first row $x_i=u_{1i}$ of its fundamental matrix generates the
von Neumann algebra of the free real sphere $S^{N-1}_{\mathbb R,+}$.
We have
\[
 L^\infty(S^{N-1}_{\mathbb R,+})=W^*(x_1,\ldots,x_N)
 \subset L^\infty(O_N^+).
\]
We will see that these two algebras are nonisomorphic for all large $N$.

We write $F$ for the free group factor \cite{openAI}. There is already a
free group in the picture. The signs of the $x_i$ are free symmetries.
Multiplying the last $N-1$ signs on the left by the first gives $N-1$
free Haar unitaries. Yet all $N$ signs together fail to recover even
$x_1^2$ \cite{zoo}. Can we find free generators for the whole row algebra?

Two other spaces enter the problem. The free projective space
$P^{N-1}_+$ corresponds to keeping the products $x_i x_j$. These
generate the fixed algebra for the antipodal map $x_i\to-x_i$,
since every even word is a product of words of length $2$. The
inclusion of the projective algebra in the sphere algebra has index
$2$ for $N\ge3$ \cite{zoo}. Its basic construction occurs as the
typical factor in the central decomposition of the rank-one
orbits of $O_M^*\times O_N^+$ for $M\ge2$ and $N\ge3$ \cite{reduction}.

For the free complex sphere $S^{N-1}_{\mathbb C,+}$ we take the first
row $y_i=v_{1i}$ of the free unitary group $U_N^+$. Free
complexification allows us to write $y_i=z x_i$ with $z$ a Haar
unitary free from the real row \cite{unitary97}. Thus $y_i^*y_j=x_i x_j$.
The missing information is precisely one free Haar unitary, the
polar part of $y_1$. For $N\ge2$ we have \cite{zoo}
\[
 L^\infty(S^{N-1}_{\mathbb C,+})\simeq L^\infty(P^{N-1}_+)*L(\mathbb Z).
\]
Keeping all the rows gives the analogous formula for the group and
its projective version $PO_N^+$. We have
\[
 L^\infty(U_N^+)\simeq L^\infty(PO_N^+)*L(\mathbb Z).
\]
At $N=2$ both projective algebras are diffuse abelian, and both
free products give $F$ \cite{unitary97,zoo}. Our main result concerns
the spheres in higher dimensions.

\begin{introthm}\label{main}
For $N\ge32$ we have
\[
 L^\infty(S^{N-1}_{\mathbb C,+})\simeq F .
\]
For $N\ge64$ we have in addition
\[
 L^\infty(S^{N-1}_{\mathbb R,+})\simeq F,\qquad
 L^\infty(P^{N-1}_+)\simeq F .
\]
In each case the isomorphism takes the invariant trace on the space
to the canonical trace on the free group factor.
\end{introthm}

To compare the row with the full matrix, recall that Brannan and Vergnioux \cite{bv} proved that $L^\infty(O_N^+)$ is
strongly $1$-bounded for $N\ge3$. This rules out an isomorphism with
$F$, by Jung \cite{jung}. The first row generates a subfactor of
infinite index \cite{zoo}, and the obstruction disappears.

Let us explain the idea of the proof. A second way of choosing a point
on a classical sphere is to take independent standard Gaussians and
divide by the length of the resulting vector. We can recover the
original Gaussians from the point of the sphere and one independent
real variable, the length. We would like to do this with a free
semicircular family $s_1,\ldots,s_N$.

There is already a difficulty with division. Multiplying each $s_i$
on the same side by the inverse of $(\sum_j s_j^2)^{1/2}$ destroys
self-adjointness. We divide on both sides, looking for a positive
invertible $r$ and self-adjoint $x_i$ such that
\[
 s_i=\sqrt N\,r^{1/2} x_i r^{1/2},\qquad \sum_i x_i^2=1 .
\]
In the scalar case $r$ would be the length divided by $\sqrt N$.
In the free case the equation determines a normalization by iteration,
and symmetry gives the sphere law. We still have to separate $r$
from the direction $x$. We do this by changing $r$ into a semicircular
variable free from $x$, keeping each $x_i$ fixed. Here is the idea.

Adjoin a semicircular variable $S$ free from the Gaussian algebra.
The path $r\cos t+S\sin t$, with $0\le t\le\pi/2$, takes us from
$r$ to $S$. The difficulty is that $S$ lies outside the algebra
in which we started. At each time we take the conditional
expectation of the velocity onto the algebra generated by the row
and the current position. This retains exactly the information needed
to differentiate the joint moments with the row. We approximate
this conditional velocity and follow the motion in both directions.
In this way we obtain a reversible change inside the original algebra.
For $N\ge32$ we obtain
\[
 L^\infty(S^{N-1}_{\mathbb R,+})*L(\mathbb Z)\simeq F .
\]
Can we now cancel $L(\mathbb Z)$? The same formula holds with
$L(\mathbb Z)$ itself in place of the sphere algebra. So even an
abelian algebra could satisfy this formula.

For $N\ge64$ we can apply the idea twice. Start on the sphere and
set aside the last coordinate $t=x_N$. The remaining coordinates
have sum of squares $1-t^2$. Normalize them to obtain a point of
the sphere in one dimension less. Separating $t$ from this new
point gives
\[
 L^\infty(S^{N-1}_{\mathbb R,+})
 \simeq L^\infty(S^{N-2}_{\mathbb R,+})*L(\mathbb Z).
\]
The right hand side is exactly what the first construction computes
in dimension $N-1$. Both constructions keep track of the antipodal
map, so we can take fixed points and recover the projective algebra.

This gives explicit free group realizations of all
$3$ algebras, independently of the isomorphism of free group factors.
For $32\le N\le63$ the first construction already gives the
projective algebra with $2$ free Haar unitaries adjoined. We use the
isomorphism of free group factors to pass from $2$ to one, as required
for the complex sphere.
The bound $32$ involves a finite calculation with noncrossing pairings.
A shorter argument by hand works for $N\ge48$.

There is also a way of using the Gaussian construction in small
dimensions. We allow an unbounded radius. Control of its logarithm
suffices to count matrix approximations. The relevant quantity is
Voiculescu's microstates free entropy dimension $\delta_0$
\cite{voiculescu,vthree}. We count a complex entry by taking its
real and imaginary parts.

\begin{introthm}\label{secondary}
For $N\ge3$ the algebras $L^\infty(S^{N-1}_{\mathbb R,+})$ and
$L^\infty(S^{N-1}_{\mathbb C,+})$ embed in $F$. Their canonical rows
$x,y$ satisfy
\[
 \delta_0(x)=N-1,\qquad \delta_0(y)=2N-2 .
\]
For every $N\ge2$ the fundamental matrix $v$ of $U_N^+$ satisfies
$\delta_0(v)=2$. For $N\ge3$, in any embedding of $L^\infty(U_N^+)$
into $L(\mathbb Z)*L(\mathbb Z)$, almost every pair of left and right
unitary rotations makes every entry and its squared modulus have
infinite mean syllable length.
\end{introthm}

The first two numbers suggest a count of parameters. A self-adjoint
matrix of size $k$ has $k^2$ real parameters, and we count this as
one unit. On the real sphere we start with $N$ such matrices and
impose one matrix equation. On the complex sphere we have $2N$ units
to begin with, and the two equations are
\[
 \sum_i y_i^*y_i=1,\qquad \sum_i y_i y_i^*=1 .
\]
For scalars these say the same thing. For matrices the difference
between the left hand sides is a sum of commutators. The
automatic equality of the two traces saves just one real parameter,
which disappears on dividing by $k^2$.

How can the whole matrix $v$ have smaller dimension than its first
row for $N\ge3$? When we count approximations to the row alone, we do not require
them to extend to approximations of $v$. The value $2$ for $v$ confirms
the equality expected by Brannan, Elzinga, Harris and Yamashita
\cite{behy}, who proved that $L^\infty(U_N^+)$ fails strong
$1$-boundedness.

In the last assertion of Theorem~\ref{secondary}, a syllable is a
nonzero power of one of the two free generators in a reduced word.
For instance $a^5b^{-2}a$ has length $3$. We weight the length
of each word by the squared modulus of its Fourier coefficient
and sum over all words. Thus even polynomials in arbitrary
bounded functions of the individual generators cannot give the
matrix $v$ for $N\ge3$. Whether $L^\infty(U_N^+)\simeq F$ in this
range remains open.

The paper is organized as follows. Sections~1-3 deal with the free
spheres, Gaussian normalization and the radial derivative. Sections~4
and 5 give the transport argument and the complex sphere isomorphism.
Sections~6-8 separate the last coordinate of the real sphere.
Sections~9-11 concern free entropy dimension and embeddings, and
Section~12 concerns the lengths of the free unitary coordinates.

\medskip

{\em Acknowledgments.} We would like to thank Claude for a careful
reading of the manuscript and for several suggestions.

\section{Invariant Wick series}

How can we recognize a point uniformly distributed on a free sphere?
The coordinates must satisfy the sphere relation, and their joint law
must be invariant under rotations. We first explain what these two
conditions mean and why they suffice. We will then construct such
coordinates inside a free group factor.

We use the compact matrix quantum groups of Woronowicz
\cite{woronowicz}. The two examples we need go back to Wang and
Van Daele-Wang \cite{vdw,wang}.

\begin{defn}\label{qgroups}
The free orthogonal group $O_N^+$ and the free unitary group $U_N^+$
are given by the universal $C^*$-algebras
\[
 \begin{split}
 C(O_N^+)&=C^*(u_{ij}\mid u_{ij}=u_{ij}^*,\ u^tu=uu^t=1),\\
 C(U_N^+)&=C^*(v_{ij}\mid v,\bar v\ {\rm unitary}),
 \end{split}
\]
where $\bar v=(v_{ij}^*)$. In both cases the comultiplication is
$\Delta(w_{ij})=\sum_k w_{ik}\otimes w_{kj}$ for the indicated
fundamental matrix $w$.
\end{defn}

Imposing commutativity of the entries gives back $O_N$ and $U_N$. The Haar state is a trace in both cases. We write
$L^\infty(G)$ for the von Neumann algebra in its GNS representation,
and $\tau$ for the resulting faithful normal trace. All free products
and identifications below are taken with respect to the specified traces.

There are good reasons to compare these algebras with free group
factors. For $N\ge3$, Vaes and Vergnioux \cite{vv} proved that
$L^\infty(O_N^+)$ is a full prime $II_1$ factor. Brannan
\cite{brannan} established the Haagerup approximation property for
both families, and Freslon \cite{freslon} proved weak amenability
with constant one for their discrete duals. Isono \cite{isono}
obtained strong solidity. In particular, as for free group factors,
the normalizer of a diffuse amenable subalgebra generates an amenable
algebra. See also Fima and Vergnioux \cite{fimav} for the orthogonal case.

A difference appears with the strong $1$-boundedness theorem of
Brannan and Vergnioux \cite{bv}. For $O_N^+$ with $N\ge3$ this puts an upper bound
of one on the free entropy dimension of every finite self-adjoint
generating family, by Jung \cite{jung}. What remains of this restriction
when we keep just one row? The resulting inclusion has infinite
index \cite{zoo}, so the finite index theorem of Brannan, Elzinga,
Harris and Yamashita \cite{behy} leaves this question open.

\begin{defn}\label{freespheres}
The free real sphere $S^{N-1}_{\mathbb R,+}$ and the free complex
sphere $S^{N-1}_{\mathbb C,+}$ are given by the universal $C^*$-algebras
\[
 \begin{split}
 C(S^{N-1}_{\mathbb R,+})&=C^*\left(x_i\ \Big|\ x_i=x_i^*,\
                                      \sum_i x_i^2=1\right),\\
 C(S^{N-1}_{\mathbb C,+})&=C^*\left(y_i\ \Big|\
                              \sum_i y_i^*y_i=\sum_i y_i y_i^*=1\right).
 \end{split}
\]
We use the traces obtained by sending $x_i\to u_{1i}$ and $y_i\to v_{1i}$
and integrating with respect to the Haar state.
\end{defn}

We write $L^\infty$ for the corresponding tracial von Neumann algebras.
The free projective space $P^{N-1}_+$ gives the subalgebra generated
by all $x_i x_j$. The following description of integration will allow
us to dispense with the other rows altogether, see
\cite{orthogonal96,unitary97,integration,spheres,magic}.

\begin{thm}\label{rowlaw}
A self-adjoint family $x_1,\ldots,x_N$ in a tracial probability
space has the law of the free real sphere as soon as $\sum_i x_i^2=1$
and its law is invariant under
\[
 x_i\to\sum_j x_j\otimes u_{ji}.
\]
The same holds for the free complex sphere with its two relations
and the action $y_i\to\sum_j y_j\otimes v_{ji}$.
\end{thm}
\begin{proof}
Invariance means that applying $\tau$ on the first leg of every
transformed word gives its original trace times $1$. For a row of
the fundamental matrix this follows from Haar invariance.

Conversely, fix a length $k$. The vector with entries
$\tau(x_{i_1}\cdots x_{i_k})$ belongs by invariance to the fixed
space of $u^{\otimes k}$, identifying fixed covectors with vectors
by conjugation. This space is spanned by the noncrossing pairings.
Place the $k$ points in order on a circle and join the partners
by chords with disjoint interiors. The corresponding tensor has
coefficient one if the indices agree at the ends of every chord,
and zero otherwise.

The scalar product of the moment vector with each such tensor is
one. Indeed, a noncrossing pairing always has a pair of neighbors.
Summing their common index replaces $\sum_i x_i^2$ by $1$. Removing
this pair and repeating proves the assertion. This determines the
moment vector, since it belongs to the span of the test vectors.
At odd lengths the fixed space is zero.

In the complex case mark each position according to whether the
letter is $y_i$ or $y_i^*$. For the corresponding product of $v,\bar v$
the fixed space is spanned by the noncrossing pairings joining
opposite marks. At each removal we use one of the two sphere
relations, and the same argument applies.
\end{proof}

For instance, on $4$ points we can pair $1$ with $2$ or with $4$.
Pairing $1$ with $3$ would force a crossing. The two remaining
pairings give tensors with squared norms $N^2$ and scalar product $N$.
Solving the two equations with right hand side one gives, for $N\ge2$,
\[
 \tau(x_i x_j x_k x_l)
 =\frac{\delta_{ij}\delta_{kl}+\delta_{il}\delta_{jk}}{N(N+1)}.
\]
Thus for $i\ne j$ we have $\tau(x_i x_j x_i x_j)=0$, just as for
free centered variables. But
\[
 \tau(x_i^2x_j^2)=\frac{1}{N(N+1)}
 \ne\frac{1}{N^2}=\tau(x_i^2)\tau(x_j^2).
\]
The coordinates themselves cannot be the free generators we seek.

What if we retain only their signs? Recall that freeness means the
vanishing of the trace on products of centered letters from successively
different algebras. For symmetries of trace zero we have only one
centered letter per algebra, up to a scalar. This leads to the following
observation, see \cite{zoo}.

\begin{prop}\label{signs}
For $N\ge2$ the signs of the real coordinates are free symmetries.
The orthogonal projection in $L^2$ of $x_1^2$ onto the algebra they generate
is the scalar $1/N$.
\end{prop}
\begin{proof}
The coordinates have no atom at zero \cite{bcz}, so their signs
are symmetries. The diagonal matrix with entries the canonical
generators $g_i$ of $\mathbb Z_2^{*N}$ is orthogonal. Thus the
row law is invariant under $x_i\to x_i\otimes g_i$. Approximating the sign by bounded odd polynomials in $L^2$
gives the same rule for the signs. A reduced product
of signs has trace zero since the corresponding product of the $g_i$
is nontrivial. The trace still vanishes on multiplying by $x_1^2$,
whose group component is $g_1^2=1$. This proves both assertions.
\end{proof}

The fourth moment above gives $\tau(x_1^4)>1/N^2$ for $N\ge2$,
so the projection really loses information. We now reverse the
problem. Starting with free generators, we will construct the row
and determine exactly what extra variable was used.

Let $s_1,\ldots,s_N$ be standard free semicirculars in the sense of
Voiculescu \cite{vfree,vcirc}. Each generates a diffuse abelian
algebra, so $M=W^*(s_1,\ldots,s_N)\simeq L(F_N)$, where $F_N$ is
the free group on $N$ generators. The obvious first attempt is to
take $x_i=s_i/\sqrt N$. The error in the sphere relation is
\[
 d=\frac1N\sum_i s_i^2-1,\qquad
 \tau(d)=0,\qquad \|d\|_2^2=\frac1N .
\]
Indeed the $s_i^2-1$ are orthogonal unit vectors in $L^2(M)$,
by freeness and the semicircular moments $\tau(s_i^2)=1$,
$\tau(s_i^4)=2$.
We correct the error by a common multiplication on both sides.

\begin{prop}\label{gaussianrow}
Put $\Psi(z)=N^{-1}\sum_i s_i z s_i$. Suppose that $b\in M$ is
positive, invertible and invariant under the free orthogonal action
$s_i\to\sum_j s_j\otimes u_{ji}$. Then
\[
 x_i=\frac1{\sqrt N}b^{1/2}s_i b^{1/2}
\]
have the law of the free real sphere if and only if $\Psi(b)=b^{-1}$.
In this case $W^*(x,b)=M$.
\end{prop}
\begin{proof}
The action preserves the semicircular law by the free Wick formula.
Indeed each noncrossing pairing of a moment contracts neighboring
matrix entries by orthogonality. Thus the substitution extends to
a normal trace preserving homomorphism on $M$. The proposed $x_i$
transform as a row, by invariance of $b$. Now
\[
 \sum_i x_i^2=b^{1/2}\Psi(b)b^{1/2},
\]
so the equivalence follows from Theorem~\ref{rowlaw} and faithfulness
of the trace. Solving for $s_i$ proves generation.
\end{proof}

Why should the equation for $b$ have a solution? To compare
$\Psi$ with the projection onto scalars put
\[
 \Pi(z)=\tau(z)1,\qquad P=I-\Pi,\qquad E=\Psi-\Pi.
\]
The solution for $\Pi$ is $b=1$. We have seen that $E(1)=d$ is
small in $L^2$. The point of Wick series is to find a norm in which
$E$ itself is small and in which we can multiply series. We recall
the construction on the full Fock space, see Mingo and Speicher
\cite{voi}.

\begin{defn}\label{wicknorm}
On $\bigoplus_{k\ge0}(\mathbb C^N)^{\otimes k}$ write $s_i=l_i+l_i^*$,
where $l_i$ tensors on the left by $e_i$. The Wick word $W_k(\xi)$
is the polynomial in the $s_i$ taking the vacuum vector to $\xi$ in degree $k$.
For $R>1$ we use the norm
\[
 |a|_R=\sum_{k\ge0}R^k\|\xi_k\|_2,\qquad a=\sum_k W_k(\xi_k),
\]
and write $\rho=R^2$. We use $\rho=11/10$ unless otherwise specified.
\end{defn}

For example $W_2(e_i\otimes e_j)=s_i s_j-\delta_{ij}1$.
In general, on an elementary tensor with indices $i_1,\ldots,i_k$
the Wick word is
\[
 \sum_{j=0}^k l_{i_1}\cdots l_{i_j}l_{i_{j+1}}^*\cdots l_{i_k}^* .
\]
This follows by induction, multiplying on the left by $s_i$ and
subtracting the contraction with the first letter. Thus products
of Wick words sum over contractions of a suffix against a prefix.
The vacuum trace is faithful on $M$, and the degree spaces are
invariant under the action since adjacent contractions intertwine it.
Hence an invariant series has invariant tensors, all of even degree.

\begin{lem}\label{oddwick}
For invariant series we have
\[
 |aa'|_R\le C|a|_R\cdot|a'|_R,\qquad
 C=\frac{1+1/(\rho\sqrt N)}{1-\rho^{-2}}.
\]
Multiplication on either side by an invariant $W_{2k}(\xi)$ costs at
most $m_k\|\xi\|_2$ in this norm, and we have
\[
 m_k=\sum_{j=0}^{2k}\rho^{k-j}N^{-(j\bmod 2)/2},\qquad
 \|W_{2k}(\xi)\|\le\left(k+1+\frac{k}{\sqrt N}\right)\|\xi\|_2 ,
\]
where the last estimate is in operator norm.
\end{lem}
\begin{proof}
Split the indices of $\xi$ into two strings of odd lengths and regard
its coefficients as a matrix. As in Proposition~\ref{signs}, the
product of the corresponding free signs must reduce to the identity
for a coefficient to be nonzero. Thus the matrix splits into blocks
indexed by the reduced word of the first string, the inverse of the
reduced word of the second. This word is nontrivial by parity. Its
first letter can be sent to any of the $N$ letters by a simultaneous
permutation of indices. Invariance gives at least $N$ blocks with
the same Hilbert-Schmidt norm. Hence each block has operator norm
at most $\|\xi\|_2/\sqrt N$.

Each contracted letter saves $R^{-2}=1/\rho$ in the product bound.
For an odd number of contractions we gain the additional factor
$1/\sqrt N$ just proved. Summing gives $m_k$ for a fixed factor,
and summing the infinite geometric series gives $C$. Finally the
creation and annihilation formula has $k+1$ even splits and $k$ odd
splits. Each term acts by the corresponding coefficient matrix tensored
with the identity on the remaining letters. This proves the last bound.
\end{proof}

To see how $E$ acts on such series, let $J$ insert a normalized
outer pair, $J\xi=N^{-1/2}\sum_i e_i\otimes\xi\otimes e_i$.
Let $L$ insert the same pair at the left end and $D$ average the left
and right insertions of this adjacent pair. If $V$ is the average
of the two cyclic rotations by one letter, then $D=VJ$. We use $J$
also from length zero, with $J^*$ zero on lengths less than $2$.

\begin{lem}\label{wickaction}
Write $a\circ h=(ah+ha)/2$ and $M_a h=a\circ h$. On positive lengths
we have
\[
 E=\frac{J+J^*}{\sqrt N}+\frac{2V}{N},\qquad
 M_d=\frac{D+D^*}{\sqrt N}+\frac{I}{N}.
\]
At length zero only the raising terms occur. In particular
$\|E\|_R\le e=(\rho+\rho^{-1})/\sqrt N+2/N$.
\end{lem}
\begin{proof}
In $N^{-1}\sum_i s_i W_k(\xi)s_i$ the two new letters can both
remain, one can contract, or both can contract. These possibilities
give the outer pair, the two rotations and the removal of the outer
pair, respectively. On the vacuum we subtract the scalar term.
For $d=N^{-1/2}W_2(J1)$ a single contraction simply replaces an end
letter by itself with coefficient $1/N$. The estimate follows since
raising and lowering cost $\rho$ and $\rho^{-1}$, respectively.
\end{proof}

The two insertions are almost orthogonal. On positive lengths we have
\[
 \|J^*D\|\le 1/N,\qquad \|J+D\|\le h_0=\sqrt{2+2/N},
\]
since contracting the shared end gives $J^*L$ equal to $1/N$ times
a cyclic permutation, and likewise at the other end.

It remains to solve one equation near $1$. We first fix the trace
by writing $a=1+h$ with $\tau(h)=0$, and ask that $a\circ\Psi(a)$
be scalar. The reason is simple. If $\Psi(a)>0$ is invertible and
$a\circ\Psi(a)=\alpha 1$, then $a=\alpha\Psi(a)^{-1}$. Indeed, with $\Psi(a)$ held fixed,
the sum of left and right multiplication by $\Psi(a)$ is bounded
below by a positive constant on $L^2$. For
$\alpha>0$ the rescaling $b=a/\sqrt\alpha$ solves our equation. The centered part of $a\circ\Psi(a)$ is $h-\mathcal F(h)$ for the
map below. The constant term of $\mathcal F$ is $-d$, so $-d$ is our first
approximation. We refine it by collecting successive powers of
$N^{-1/2}$. The three estimates we need control the error, the rate
of contraction and the size of the final change of variables.

\begin{lem}\label{wickest}
For $N\ge32$ put
\[
 \mathcal F(h)=-d-P(Eh+d\circ h+h\circ Eh).
\]
In the space of centered invariant self-adjoint series there is a
Wick polynomial $h_*$ such that
\[
 |\mathcal F(h_*)-h_*|_R<0.000364,\qquad
 \|\mathcal F'(h_*)\|_R<0.903,\qquad \|E(h_*+d)\|<0.083 ,
\]
where the last estimate is in operator norm.
\end{lem}
\begin{proof}
Put $w=W_4(J^2 1)$, the nested pair tensor. We have
$Ed=(1+w+2d)/N$. We first estimate
\[
 -\mathcal F'(-d)=P(E+M_d-M_d E-M_{Ed}).
\]
The following table bounds the blocks from a positive length to
another positive length, before weighting by $R$.
\[
 \begin{array}{c|ccccc}
 \text{change}&4&2&0&-2&-4\\ \hline
 \text{bound}& h_0/N & (h_0+1/N)/\sqrt N & (2+6/N)/N &
 (h_0+3/N)/\sqrt N & 2/N.
 \end{array}
\]
Here are details. Every interior split of the nested pair tensor has
matrix norm at most $1/\sqrt N$ because the outer pair crosses the split, and
its middle split has norm $1/N$. In degree change $4$ the two terms
up to a common factor $-1/N$ are $DJ$ and insertion of $w$ averaged
over both ends. For left insertion, the cross term of $LJ$ and
insertion of $w$ has norm at most $1/N$, since contracting the first
two letters of $w$ with the normalized pair gives $1/N$ times that
pair. The bound $h_0$ follows, and the same applies at the right.
For change $-4$ just add the norms.
For change $2$, apart from the one-contraction term of $-M_w/N$,
the block is
\[
 \frac{1}{\sqrt N}\left(\left(1-\frac1N\right)J+
 D\left(I-\frac2N(I+V)\right)\right).
\]
The parenthesis following $D$ is a contraction, so the bound follows
from $\|J^*D\|\le 1/N$. For change $-2$ the formula has $J^*,D^*$
in place of $J,D$. Bound the term $-2D^*V/N$ separately and apply
the adjoint estimate to the other two terms. In change zero the leading
terms are $(2V-DJ^*)/N=V(2I-JJ^*)/N$. The remaining terms are
$-D^*J/N$, the middle split of $-M_w/N$, and $-2(V+I)/N^2$,
giving the indicated bound. Multiplication of the table by
$\rho^2,\rho,1,\rho^{-1},\rho^{-2}$ and summation gives less than $0.706$.

We describe the finite calculation of $h_*$ and the errors. Write
$[\pi]$ for the unit tensor of a noncrossing pairing of $2k$ letters,
with coefficient $N^{-k/2}$ when the indices coincide along the pairs and
zero otherwise. We record terms as $c N^{-i/2}[\pi]$ with $c$ integral.
In multiplication, contracting $j$ letters and closing $l$ loops
increases the sum of orders by $j-2l$, since a loop contributes $N$.
This number is at least zero, because each loop uses at least $2$ contractions. In $E$ the raising term adds an outer
pair at cost $1/\sqrt N$ and each rotation costs $1/N$. Removing the two ends
costs $1/\sqrt N$ when they are paired and $N^{-3/2}$ otherwise, in which case we
join their partners. On scalars only the raising term occurs.

Start with $a=1$. For $i=1,\ldots,9$, append to $a$ the terms of
order $i$ of $-P(a E(a))$. Set $h_*=a-1$ and $v=h_*+d$. The recursion
solves $P(a+a E(a))=0$ through order $9$ and is unique since $E$
increases order. In particular $a$ is self-adjoint. Indeed
$a(1+E(a))$ is scalar through this order and $1+E(a)$ is invertible
by its finite geometric series modulo higher orders. Hence the
reverse product is also scalar through this order, and taking adjoints
gives the same recursion. Equivalently, one can check invariance of
the coefficients under reversal directly.

For a polynomial $y$ with coefficients $c_{i,\pi}$ use the following
bounds at each order and half-length.
\[
 B_{ik}(y)=Q^i\left(\prod_{j=1}^{k-1}(1+jQ^2)
      \sum_{\pi\,\text{on }2k}c_{i,\pi}^2\right)^{1/2},
 \qquad Q=0.176777\ge 1/\sqrt N.
\]
Indeed each pairing joins odd to even positions and thus describes
a permutation of $k$ letters. For permutations $\sigma,\omega$ the Gram
entry is $N^{\#\mathrm{cycles}(\sigma^{-1}\omega)-k}$. Summing over
all permutations bounds the row sums by the displayed product, by
inserting a new letter as a fixed point or after any previous letter.
This also bounds the norm of the Gram matrix.

Let $f$ be $P(a+E(a)+h_* E(a))$ retaining in the last product all
contractions of terms whose input orders sum to at most $10$. The finite sums needed
are as follows, with $1/\sqrt N$ replaced by $Q$ throughout their bounds.
\[
\begin{aligned}
 \sum_{i,k}\rho^k B_{ik}(f)&<0.000129,\\
 \sum_{i+j>10,\ k,l\ge0}
   B_{ik}(h_*) B_{jl}(E(a))\min(m_k \rho^l,m_l \rho^k)&<0.000235,\\
 \sum_{i,k}m_k\big(e B_{ik}(v)+B_{ik}(E(v))\big)&<0.197,\\
 \sum_{i,k}(k+1+Qk)B_{ik}(E(v))&<0.083 .
\end{aligned}
\]
For reproducibility the accompanying program \texttt{small32.py}
evaluates these sums by rational arithmetic, rounding square roots up
to multiples of $10^{-15}$. The first two lines bound the residual
since symmetrization cannot increase the norm.
The split into two sums is by input orders. In particular we keep
every term of $E(a)$, even beyond order $10$. The cutoff applies only
to $h_* E(a)$. As a check the numbers of terms with nonzero
coefficients in $h_*$, $E(a)$ and $f$, counting different orders
separately, are $7611,16109,25989$ respectively.
The third line bounds the derivative correction
$P(M_v E+M_{E(v)})$, and the fourth gives the operator norm bound.
\end{proof}

The supplementary program \texttt{verify.py} checks the derivative
table independently at $N=32$ and input lengths $2,4,6,8,10$.
In the pairing bases it tests positivity of the difference between
the squared bound times the input Gram matrix and the pullback of
the output Gram matrix. The estimates above apply to all lengths.
The same program checks the numerical inequalities used below in
Sections~2 and 5-8 at the indicated endpoints.

\section{Normalizing a semicircular family}

We use the polynomial in Lemma~\ref{wickest} as the starting point
for the iteration of $\mathcal F$. We need to control both the size of the
normalizing operator $b$ and its condition number. The bound on
$\|b\|$ will allow us to invert the radial Jacobian in Section~3.
The bound on $\|b\|\cdot\|b^{-1}\|$ will enter the estimate for
the reciprocal function in Section~5.

\begin{lem}\label{scaling}
For $N\ge32$ there is an invariant positive invertible $b\in M$ with
$\Psi(b)=b^{-1}$. We can arrange
\[
 \|b\|\cdot\|b^{-1}\|<3,\qquad \|b\|<2.5 .
\]
The powers $b^{\pm1/2},b^{\pm1}$ admit approximation by polynomials
in operator norm with their difference quotients converging in spatial
tensor norm.
\end{lem}
\begin{proof}
The quadratic term of $\mathcal F$ has bilinear norm at most $Ce<2.8$.
The preceding lemma gives a contraction on $|h-h_*|_R\le0.005$, since
\[
 \begin{split}
 0.000364+0.903(0.005)+2.8(0.005)^2&<0.005,\\
 0.903+2(2.8)(0.005)&<1 .
 \end{split}
\]
Write $h$ for its fixed point and set $z=E(1+h)$.
On length $2k$ with $k\ge1$, the cost of $E$ from Wick norm to
operator norm is at most
\[
 \frac1{\rho^k}\left(\frac{k+2}{\sqrt N}+\frac{5k+2}{N}
                      +\frac{2k}{N^{3/2}}\right)
 <1.5.
\]
Indeed all interior splits of $J\xi$ gain $1/\sqrt N$ from the outer pair,
and the remaining terms use Lemma~\ref{oddwick}. With $1/\sqrt N$
replaced by $Q=0.176777$, the quotient of this affine numerator
by $\rho^k$ takes its maximum at $k=9$.

We have $z=d-Ed+E(h+d)$ with $\|E(h+d)\|<0.083+1.5(0.005)$.
Put $A=1-2/N$ and $w=W_4(J^2 1)$ as before. The pure creation terms of $Ad-w/N$ insert
$A J1/\sqrt N$ and $-J^2 1/N$ on the left. Their sum has norm at most
$\sqrt{A^2/N+1/N^2+2A/N^{5/2}}$, by the same cross term estimate as
in degree change $4$ above. The pure annihilation terms are the
adjoints. Adding the interior splits gives
\[
 \|d-Ed+1/N\|\le
 2\sqrt{\frac{A^2}{N}+\frac1{N^2}+\frac{2A}{N^{5/2}}}
 +\frac A N+\frac1N\left(\frac2{\sqrt N}+\frac1N\right)<0.381,
\]
since each summand is increasing in $1/\sqrt N$ up to $Q$. Thus
$0.497\,1\le 1+z\le 1.472\,1$.
The fixed point equation reads $(1+h)\circ(1+z)=\alpha 1$.
Writing $U=(1+z)^{-1}$, the unique solution is $1+h=\alpha U$,
by invertibility of the sum of left and right multiplication by
$1+z$ on $L^2$. Taking traces gives $\alpha=1/\tau(U)$.
Since $\Psi(1+h)=1+z$, the operator $b=U/\sqrt{\tau(U)}$ has the
desired property. The spectral bounds give
$\|b\|\cdot\|b^{-1}\|\le1.472/0.497$ and
$\|b\|\le\sqrt{1.472}/0.497$.

Finally $|z|_R<\infty$, and $\partial_i W_k$ splits at each occurrence
of $i$ into the corresponding two Wick words. A split after $j$
preceding letters is bounded in spatial tensor norm by
$(j+1)(k-j)\|\xi_k\|_2$. Indeed expand both Wick words into creations
and annihilations. Each term is an ampliation, up to permutations, of
a matrix of coefficients of Hilbert-Schmidt norm at most $\|\xi_k\|_2$.
The polynomial loss is absorbed by $R^k$. For powers of $1+z$ the
binomial series and its termwise difference quotients converge by
$\|z\|<1$ and the product rule. Truncating first this series and then
the Wick series of $z$ proves the assertion.
\end{proof}

For $N\ge48$ there is a shorter verification of Lemma~\ref{scaling}
which avoids the finite calculation in Lemma~\ref{wickest}. Take
$\rho=13/10$ and center the iteration at $-d$. Write $u=W_4(L^2 1)$
for the adjacent pair tensor. The Wick rules give
\[
 Ed=\frac{1+w+2d}{N},\qquad d^2=\frac{1+u+d}{N}.
\]
In $\mathcal F(-d)+d=P(Ed+d^2-d\circ Ed)$ the terms in lengths $2,4,6$
are respectively
\[
 \frac{2N-3}{N^2}d,\qquad \frac{(N-1)w+(N-2)u}{N^2},
 \qquad -\frac{D w}{N^{3/2}} .
\]
Indeed the one and two contractions in $d\circ w$ give $w/N$ and
$d/N$. Since $\langle u,w\rangle_2=1/N$, the residual is bounded by
\[
 \frac{(2-3/N)\rho}{N^{3/2}}+\frac{(1-1/N)h_0\rho^2}{N}
 +\frac{\rho^3}{N^{3/2}}<0.064 .
\]
With this $\rho$, the derivative table gives $\|\mathcal F'(-d)\|_R<0.557$.
For the bilinear term $a\circ Eh$, the raising term $J/\sqrt N$ in $E$
has a gain $1/\sqrt N$ at every interior split. On input length $2k\ge2$
its contribution to the product bound is at most
\[
 \frac{\rho}{\sqrt N}\left(1+\frac1{\sqrt N}\sum_{j=1}^{2k+1}\rho^{-j}
 +\rho^{-2k-2}\right)
 \le\frac{\rho}{\sqrt N}\left(1+\frac{\rho^{-1}+\rho^{-2}+\rho^{-3}}{\sqrt N}
 +\rho^{-4}\right),
\]
since $1-\rho/((\rho-1)\sqrt N)>0$. For the other terms add
$C(2/N+1/(\rho\sqrt N))$.
The total is less than $0.719$. Thus the ball $|h+d|_R\le0.24$
is preserved and the iteration contracts, since
\[
 0.064+0.557(0.24)+0.719(0.24)^2<0.24,\qquad
 0.557+2(0.719)(0.24)<1 .
\]
At $N=48$ the estimate from Wick norm to operator norm takes
its largest value at $k=3$, giving a bound $0.498$.
Hence
\[
 \|z+1/N\|\le
 \left(1-\frac2N\right)\left(\frac2{\sqrt N}+\frac1N\right)
 +\frac1N\left(2+\frac3{\sqrt N}\right)+0.498(0.24)<0.467 .
\]
This gives $0.512\,1\le 1+z\le 1.467\,1$. The argument of
Lemma~\ref{scaling} from the scalar equation onwards applies unchanged.

We now return to $N\ge32$. Set
\[
 r=b^{-1},\qquad x_i=N^{-1/2}b^{1/2}s_i b^{1/2},\qquad
 \Phi_x(h)=\sum_i x_i h x_i .
\]
Then $\sum_i x_i^2=1$ and $s_i=\sqrt N\,r^{1/2}x_i r^{1/2}$.
By Proposition~\ref{gaussianrow} the family $x$ has the real sphere
law. In particular
\[
 W^*(x)=L^\infty(S^{N-1}_{\mathbb R,+}),\qquad W^*(x,r)=M.
\]

We need estimates for the same coefficients acting on $2$ different
Hilbert spaces. In the first estimate we allow countably many extra
free semicirculars. We continue to write $F_k$ for the free group on $k$ generators,
allowing $k=\infty$ for a countably infinite set of generators.

\begin{lem}\label{twobounds}
For $N\ge32$ we have
\[
 -0.417 I\le \Psi\le1.417 I,\qquad
 \left\|\sum_i x_i\otimes x_i^{opp}\right\|<1 .
\]
The first bound is on $L^2(M*L(F_\infty))$ and the second is in
the spatial tensor product.
\end{lem}
\begin{proof}
The same Wick calculation with the extra free semicirculars as
additional letters gives $\|\Psi-\Pi\|_{2\to2}\le 2/\sqrt N+2/N<0.417$.
Indeed the outer pair insertion still has norm one and the rotations
now include projections onto the first $N$ letters at the moved
position. For the spatial norm write $x_i=A_i+A_i^*$ where
$A_i=N^{-1/2}b^{1/2}l_i b^{1/2}$. The row $(A_i)_i$ has norm at most
$\|b\|/\sqrt N$ and the column of the $x_i^{opp}$ has norm one. The sum
and its adjoint therefore give a bound $2\|b\|/\sqrt N<1$.
\end{proof}

\section{The radial conjugate variable}

The equation $s_i=\sqrt N\,r^{1/2}x_i r^{1/2}$ allows us to vary
the radius while keeping the direction fixed. We compute the divergence
of this variation in the original semicircular coordinates. The two
terms of the resulting conjugate variable come from the Gaussian
quadratic form and the change of variables, respectively.

Write $\mathcal D=M\bar\otimes M^{opp}$ and $Tr=\tau\otimes\tau$
on $\mathcal D$, extended to matrices by summing the diagonal traces.
We identify $a\otimes b^{opp}$ with the elementary map $h\to ahb$,
so multiplication corresponds to composition. We compute free Jacobians
in matrices over $\mathcal D$. In particular, when we invert a spatial
tensor we use the inverse inside $\mathcal D$ only. Following Voiculescu \cite{vfive}, for polynomials
over $W^*(x)$ we denote by $\partial_r$ the formal difference quotient
which kills the coefficients and takes $r$ to $1\otimes1$.

\begin{prop}\label{score}
For every polynomial $H$ in $r$ with coefficients in
$W^*(x)=L^\infty(S^{N-1}_{\mathbb R,+})$ we have
\[
 \tau\big((N\Phi_x(r)-(N-1)r^{-1})H\big)=Tr(\partial_r H).
\]
In particular the expression inside parentheses is the conjugate
variable of $r$ relative to the real sphere.
\end{prop}
\begin{proof}
First take coefficients polynomial in $x$. Put $a=r^{1/2}$,
$C_r h=aha$ and $A=\sqrt N\,C_r$, acting also diagonally on columns.
Write $R=J_s r$, $X=J_s x$, with the output index first. We use
the column $V$ and the row $T_x$ given by
\[
 (Vh)_i=A'[h]x_i,\qquad T_x k=\sum_i(x_i k_i+k_i x_i).
\]
Differentiating $s=Ax$ and $\sum_i x_i^2=1$ gives
\[
 I=AX+VR,\qquad T_x X=0 .
\]
These identities follow by polynomial approximation in
Lemma~\ref{scaling}. The limiting Jacobians are unambiguous since
semicircular difference quotients are closable in $L^2$, by integration
by parts against polynomial tensors. For functions of $r$ we may also
differentiate the power series about $\|r\|1$. Indeed
$\left\|1-r/\|r\|\right\|<1$, so for the square root and its inverse the first
and second derivative series converge absolutely in projective tensor
norm. They can therefore be composed with the spatial Jacobians above.

We first recover $R$ from the two identities. Put
$\Omega_x=\sum_i x_i\otimes x_i^{opp}$. We have
\[
 (A^{-1}Vh)_i=a^{-1}a'[h]x_i+x_i a'[h]a^{-1}.
\]
Applying $T_x$ gives the sum of $a^{-1}a'[h]+a'[h]a^{-1}$ and
its image under $\Phi_x$, since $\sum_i x_i^2=1$. The sum inside
$\Phi_x$ is $a^{-1}ha^{-1}$ by differentiation of $a^2=r$. Hence
\[
 W=T_x A^{-1}V=(I+\Omega_x)C_r^{-1}.
\]
In particular $W$ is invertible in $\mathcal D$ by
Lemma~\ref{twobounds}. Applying $T_x A^{-1}$ to $I=AX+VR$ and
then multiplying by $V$ on the right gives successively
\[
 R=W^{-1}T_x A^{-1},\qquad RV=1,\qquad XV=0 .
\]
Thus $J_s H\,V=\partial_r H$ by the chain rule, since this
differentiation fixes every coefficient of $H$.

Use a dot for variation of $r$ in direction $H$, keeping $x$ fixed.
In differentiating $VH=A'[H]x$ with respect to $s$, the terms
coming from $x,r,H$ give respectively
\[
 J_s(VH)=\dot A X+\dot V R+V J_s H.
\]
Here $\dot V h=A''[H,h]x$, by symmetry of the second derivative.
Substitute $X=A^{-1}(I-VR)$ and cycle the rectangular factors
under the trace. The result is
\begin{align*}
 Tr(J_s(VH))
 &=N\,Tr(\dot A A^{-1})+Tr\big(R(\dot V-\dot A A^{-1}V)\big)
      +Tr(\partial_r H)\\
 &=N\,Tr(\dot A A^{-1})+Tr(W^{-1}\dot W)+Tr(\partial_r H).
\end{align*}
Indeed differentiating $T_x A^{-1}V$ gives
$\dot W=T_x A^{-1}(\dot V-\dot A A^{-1}V)$. On the other hand,
from $W=(I+\Omega_x)C_r^{-1}$ we get $\dot W=-W\dot A A^{-1}$.
Thus the second trace cancels one of the $N$ copies of the first.
The two multiplication terms of $\dot A A^{-1}$ have total trace
\[
 Tr(\dot A A^{-1})=2\tau(a^{-1}a'[H])=\tau(r^{-1}H).
\]
Finally semicircular integration by parts gives
\[
 Tr(J_s(VH))=\sum_i\tau(s_i(VH)_i)=N\tau(\Phi_x(r)H).
\]
The last equality follows by varying
$\frac12\sum_i\tau(s_i^2)=\frac N2\tau(r\Phi_x(r))$ at fixed $x$
and using the trace symmetry of $\Phi_x$. Comparing the two formulas
proves the assertion. Bounded strong approximation of the coefficients
gives the general case.
\end{proof}

For scalar variables the same expression reduces to $Nr-(N-1)/r$,
the negative logarithmic derivative of the classical radial density
proportional to $r^{N-1}e^{-Nr^2/2}$.

\section{Separating one variable}

Guionnet and Shlyakhtenko studied free diffusions for convex
potentials \cite{gsdiff} and introduced free monotone transport
\cite{gs}. For transport with convex potentials see Dabrowski,
Guionnet and Shlyakhtenko \cite{dgs}, and for conditional transport
see Jekel \cite{jekel}. Our problem is to leave a coefficient algebra
$B$ fixed and replace a single variable $X$ by a semicircular free
from $B$. Take a standard semicircular $S$ free from $B,X$.
The curve $Y(t)=X\cos t+S\sin t$ joins $X$ to $S$. We want to
reach a semicircular inside $W^*(B,X)$. To do this we
retain only the conditional expectation of the velocity given
$B,Y(t)$. We will approximate this velocity by reversible changes of
variables and compare the two motions in both directions.

Let $B\subset M$ be tracial von Neumann algebras with faithful normal
trace $\tau$ and $X=X^*\in M$. The conjugate variable $J(X)$ relative
to $B$ is the element of $L^2(W^*(B,X))$, when it exists, satisfying
\[
 \tau(J(X)H(X))=(\tau\otimes\tau)(\partial_X H(X))
 \qquad (H\in B\langle X\rangle).
\]
Here we differentiate formal polynomials with $\partial_X X=1\otimes1$
and $\partial_X B=0$. One may first use a weakly dense unital
$*$-subalgebra of $B$ by bounded strong approximation. The identity
persists upon adjoining free variables to the coefficients. Indeed,
on a centered alternating word from $W^*(B,X)$ and the new free algebra
involving a letter of the latter, each differentiation leaves at least
one side of trace zero. The left hand side vanishes as well.

Work in $\mathcal M=M*L(F_\infty)$ and consider functions of one
self-adjoint variable over $B$. A trace polynomial is a polynomial
with coefficients in $B$ allowing also scalar traces of such polynomials.
We use smooth functions $K_j$ on bounded self-adjoint inputs in
$\mathcal M$, with self-adjoint values, approximable on operator norm
balls together with their first derivative in operator norm by trace
polynomials over $B$. We require, with a common constant $L$,
\[
 \|K_j(z)-K_j(w)\|_2\le L\|z-w\|_2,\qquad
 \|K_j(z)\|\le L(1+\|z\|).
\]
We allow $K=\lim_j K_j$ uniformly in $L^2$ on each operator norm ball,
including constant sequences. These conditions apply to finite sums of
$a f(z)b$ with $a,b\in B$ and $f$ smooth with derivative constant off
a compact interval, by Fourier inversion on the compactly supported
part of $f'$ and the exponential difference formula. The approximation implies that $K$
preserves subalgebras containing $B$ and commutes with trace preserving
automorphisms fixing $B$ pointwise.

We begin with a change of variables which allows the position to
move while preserving its joint law with the coefficients.

\begin{lem}\label{hamflow}
Let $Z=Z^*\in\mathcal M$ have conjugate variable $D(Z)$ over $C$, with $D$
satisfying the same regularity assumptions as $K$ with $C$ in place
of $B$. For a standard semicircular $P$ free from $C,Z$ the flow
\[
 Z'=P,\qquad P'=-D(Z)
\]
acts by trace preserving automorphisms of $W^*(C,Z,P)$ fixing $C$.
\end{lem}
\begin{proof}
The Lipschitz bound gives an invertible flow on $L^2$. For bounded
initial data the solutions stay bounded in operator norm on finite
time intervals, by the linear growth estimate on Euler sums and
$L^2$ closedness of operator norm balls.

To prove preservation of the joint law with $C$, take a scalar test
$G$ given by the trace of a word in $Z,P$ and $C$. We have
\[
 dG(Z,P)[P,-D(Z)]=0.
\]
Indeed, marking an occurrence of $Z$ and inserting $P$, then integrating
by parts in $P$, gives a sum over pairs of marked letters $Z,P$. Each pair
contributes the product of the traces of the two remaining arcs. Marking
$P$ first and integrating by parts in $Z$ gives the same sum with a minus
sign. The product rule extends this to products of traces.

Let $G_u^j$ be the test after time $u$ under the smooth approximate
flow with $D_j$ replacing $D$. The preceding identity holds with
$G_u^j$ in place of $G$, still at the original point in the direction
$(P,-D(Z))$. Indeed the Euler scheme for the smooth flow and its
first variation converge in operator norm on finite time intervals.
For the variation, differentiate the integral equation and use
Gronwall's inequality. The derivative of $D_j$ is bounded and uniformly
continuous on the ball containing the trajectories, by the assumed
polynomial approximation. Each finite scheme and its first variation
in turn admit trace polynomial approximation by composition.
Differentiating the flow law at time zero in the initial variables gives
\[
 \frac{d}{du}G_u^j(Z,P)
 =dG_u^j(Z,P)[P,-D_j(Z)]
 =dG_u^j(Z,P)[0,D(Z)-D_j(Z)] .
\]
On compact time intervals the derivative of the approximate flow is
bounded in $L^2$ by the common Lipschitz estimate. The derivative of the
test is bounded in $L^2$ on the common operator norm ball by the product
rule. Integration and $L^2$ convergence of the flows now prove the
assertion. The inverse flow recovers the inputs, so the two pairs
generate the same algebra over $C$. This proves the lemma.
\end{proof}

From now on assume $J(X)=K(X)$ over $B$ and, for some $m>0$,
\[
 \langle K(z)-K(X),z-X\rangle_2\ge m\|z-X\|_2^2
 \qquad (z=z^*\in\mathcal M).
\]
We can restrict to $M=W^*(B,X)$. Use one of the extra semicircular
generators as $S$ and reserve the rest as momenta. Put $T=\pi/2$.
For $0<t\le T$ write
\[
 a=\cos t,\quad b=\sin t,\quad Y=Y(t)=aX+bS,\quad O=Y'(t)=-bX+aS.
\]
Use $C=W^*(B,Y)$. The conjugate variable of $X$ over $C$ is
\[
 D_{t,Y}(X),\qquad D_{t,y}(z)=K(z)+\frac{a^2}{b^2}z-\frac a{b^2}y.
\]
Indeed $\partial_X-(a/b)\partial_S$ annihilates $Y$, sends $X$ to
$1\otimes1$, and has integration by parts variable $K(X)-(a/b)S$.
Testing on polynomials in $Y$ over $B$ gives $E_C K(X)=(a/b)E_C S$,
where $E_C$ denotes trace preserving conditional expectation. Thus the
conditional velocity of the first coordinate is
\[
 v=E_C O=b E_C(K(X)-X).
\]
Apply Lemma~\ref{hamflow} with $Z=X$ and $D=D_{t,Y}$, keeping $Y$
fixed. We use a fresh free semicircular momentum at each step.
The output $Q$ replaces $X$ and $(Y-aQ)/b$ replaces $S$. Since
$W^*(B,X,S)=W^*(C,X)$, the change extends to an automorphism of
$\mathcal M$ fixing the unused generators. It also fixes all earlier
outgoing momenta, which are free from the current pair and $B$.

The point of these automorphisms is that our estimate at $X$ still holds
with the current $Q$ in its place. Indeed apply the estimate to
the inverse image of the comparison point and use that the automorphism
fixes $B$ and intertwines $K$. The same applies after any number
of such changes and for either time direction.

We next compare the positions of two evolutions with the same initial
momentum. Only one of them has to start on this orbit.

\begin{lem}\label{hamstep}
Consider two flows with the same fresh semicircular momentum. Use
$D_{t,Y}$ starting at $X$ and $D_{t,y}$ starting at an arbitrary
self-adjoint position in $\mathcal M$, with $y=y^*\in\mathcal M$. Put
\[
 \lambda=m+a^2/b^2,\qquad d=\frac{a}{m b^2+a^2}\|y-Y\|_2 .
\]
If $e$ is the position difference in time rescaled by $\sqrt\lambda$,
we have
\[
 \|e(\pm\eta)\|_2\le\theta\|e(0)\|_2+c_4 d
\]
for some $\eta>0$, $0<\theta<1$ and $c_4>0$ independent of $t$
and the starting data.
\end{lem}
\begin{proof}
The common momentum gives $e'(0)=0$. Subtract the equations and
divide by $\lambda$. By the estimate at the moving reference position
we have
\[
 \|e''\|_2\le c_1\|e\|_2+d,\qquad
 \langle e'',e\rangle_2\le-\|e\|_2^2+d\|e\|_2 ,
\]
where $c_1=\max(1,L/m)$. For small $|u|$ the integral
equation gives
\[
 \|e(u)-e(0)\|_2+|u|\cdot\|e'(u)\|_2
 \le c_2 u^2(\|e(0)\|_2+d).
\]
Indeed take the supremum of the first estimate for $e''$ on the
interval and absorb the resulting $c_1 u^2/2$ term. Hence
$(\|e\|_2^2)''/2\le\|e'\|_2^2-\|e\|_2^2/2+d^2/2
\le-\|e(0)\|_2^2/8+c_3d^2$ on a sufficiently short fixed interval.
Integrating twice up to either $\eta$ or $-\eta$ and taking square
roots gives the result.
\end{proof}

One step will mean a flow of duration $\eta/\sqrt\lambda$, taken
with a fresh momentum, and a reverse step uses the negative duration.
Split the extra semicirculars into $2$ infinite families and reserve
the second for auxiliary momenta. Write $\mathcal M_0$ for the
algebra generated by $M$ and the first family, which includes $S$.
For any $B\subset\mathcal P\subset\mathcal M_0$ and bounded
$y=y^*\in\mathcal P$, start at zero and use $l$ steps with input $y$
and auxiliary momenta $P_1,\ldots,P_l$. Write $Z_l(y)$ for the final
position. Put
\[
 R_t(z)=b(K(z)-z),\qquad V_{t,l}(y)=E_{\mathcal P}R_t(Z_l(y)).
\]
This gives the desired approximation to the conditional velocity.

\begin{lem}\label{velocity}
The element $V_{t,l}(y)$ belongs to $W^*(B,y)$ and is independent of
$\mathcal P$ and the auxiliary momenta. We have
\[
 \|V_{t,l}(y)-v\|_2\le c_5(\|y-Y\|_2+\theta^l)
\]
with $c_5$ independent of $y,t,l$. If $\mathcal P$ contains $X,S$
and $Q_l$ is the position after $l$ steps starting at $X$ with
input $Y$, then
\[
 \|E_{\mathcal P}Q_l-E_C X\|_2\le2\theta^l\|X\|_2
\]
for either choice of time direction.
\end{lem}
\begin{proof}
Put $A=W^*(B,y)$ and $H=W^*(P_1,\ldots,P_l)$. The equations
give $R_t(Z_l(y))\in W^*(A,H)$.
On this algebra $E_{\mathcal P}=E_A$. Indeed the linear span of $A$
and the reduced words from $A,H$ involving a centered letter from $H$
is dense in $L^2(W^*(A,H))$. Every such word is orthogonal to
$L^2(\mathcal P)$ by freeness of $H$ and $\mathcal P$. This proves
both the range assertion and independence of the ambient algebra.
Any other choice of free momenta gives the same answer, since the
isomorphism over $A$ matching the momenta intertwines the flows and
the expectations onto $A$. More generally a trace preserving
isomorphism matching $2$ inputs over $B$ matches their velocities.
Indeed it extends to the free products with the auxiliary momenta,
and trace polynomial approximation intertwines $K$ under this extension.

Enlarge $\mathcal P$ to include $X,S$ and use the same momenta for
the three positions $Z_l(y), Z_l(Y), Q_l$. The law of $Q_l$
over $C$ is that of $X$. Iterating Lemma~\ref{hamstep} gives
\[
 \|Z_l(y)-Q_l\|_2\le\theta^l\|X\|_2+c_4 d/(1-\theta),\qquad
 \|Z_l(Y)-Q_l\|_2\le\theta^l\|X\|_2 .
\]
Since $E_C R_t(Q_l)=v$, we can write
\[
 V_{t,l}(y)-v
 = E_{\mathcal P}\big(R_t(Z_l(y))-R_t(Z_l(Y))\big)
   +E_C\big(R_t(Z_l(Y))-R_t(Q_l)\big).
\]
The first bound follows by the Lipschitz estimate for $R_t$,
since $a^2+mb^2\ge\min(1,m)$. For the second, the projections of
$Z_l(Y)$ onto $\mathcal P$ and $C$ agree and $E_C Q_l=E_C X$. Thus
\[
 E_{\mathcal P}Q_l-E_C X=(E_{\mathcal P}-E_C)(Q_l-Z_l(Y)),
\]
which gives the result in both directions. The same proof applies to
any fresh momenta free from $\mathcal P$, by equality of the joint laws.
\end{proof}

All these estimates hold for the images of $X,S$ under the preceding
automorphisms in $\mathcal M_0$, with the corresponding $Y,v$.
We now integrate the approximating velocity. Fix $\epsilon>0$ and $l$.
To check continuity in $t$ on $[\epsilon,T]$, write each step on the fixed time interval
$[0,\eta]$ with vector field
\[
 (Z,P)\to\lambda^{-1/2}\big(P,-D_{t,y}(Z)\big).
\]
The scalar coefficients and their $t$ derivatives are bounded there.
The field is uniformly Lipschitz in $Z,P,y$ for the $L^2$ norm and
continuous in $t$ uniformly on bounded $L^2$ sets. The integral equation
and Gronwall's inequality give the same properties for each step,
hence by composition and projection for $V_{t,l}$. By density we get
an invertible flow $U^l_{s,t}$ of $\dot y=V_{t,l}(y)$ on the self-adjoint
part of $L^2(\mathcal M_0)$, from time $s$ to time $t$. Both directions
preserve the self-adjoint part of $L^2(\mathcal P)$ for each input
algebra and commute with the isomorphisms above, by uniqueness.
The Lipschitz bounds for this flow may depend on $l,\epsilon$.

We compare this flow with a path made of small rotations, changing
the pair at each node without changing its rotated first coordinate.
Subdivide $[s,T]$ with $0<s<T$ into $n$ equal intervals of length $h$,
with endpoints $t_i$. Begin with $X,S$. At each $t_i$, including
both endpoints, take $k$ conditional steps with fresh momenta in
$\mathcal M_0$. Write $(X_i^-,S_i^-)$ and $(X_i^+,S_i^+)$ for the
pairs before and after the steps. With $a_i=\cos t_i$, $b_i=\sin t_i$,
we have
\[
 Y_i=a_i X_i^-+b_i S_i^-=a_i X_i^++b_i S_i^+,\qquad
 O_i^\pm=-b_i X_i^\pm+a_i S_i^\pm .
\]
The input at the next node is the output at the current node. Hence
\[
 Y_{i+1}=(\cos h)Y_i+(\sin h)O_i^+,\qquad
 Y_{i-1}=(\cos h)Y_i-(\sin h)O_i^- ,
\]
whenever the indices occur. Each pair has the joint law of $X,S$ with
$B$. Thus $Y_0=X\cos s+S\sin s$ and $Y_n$ is standard semicircular
free from $B$. We allow the comparison to begin at a later node
so as to use the same path for several approximating flows.

\begin{lem}\label{rotatepath}
Fix $s\le\epsilon<T$ with $(\epsilon-s)/(T-s)$ rational and let
$n\to\infty$ through subdivisions containing $\epsilon$. Taking
$k=n$, for each fixed $l$ we have
\[
 \begin{split}
 \limsup_n\|U^l_{\epsilon,T}(X)-Y_n\|_2
     &\le c_7(\epsilon+\theta^l),\\
 \limsup_n\|U^l_{T,\epsilon}(Y_n)-X\|_2
     &\le c_7(\epsilon+\theta^l),
 \end{split}
\]
where $c_7$ is independent of $s,\epsilon,l$.
\end{lem}
\begin{proof}
Let $\epsilon=t_r$. We have $\|Y_r-X\|_2\le c\epsilon$, since
$\|Y_0-X\|_2\le cs$ and each increment is bounded by $ch$ in $L^2$.
For $i\ge r$ write $\mathcal P_i$ for the past, generated by $B$, the original
pair and the incoming momenta used strictly before node $i$. Put
$C_i=W^*(B,Y_i)$ and $v_i=E_{C_i}O_i^-=E_{C_i}O_i^+$, where equality
holds since the change of variables fixes $C_i$. We have
\[
 \|E_{\mathcal P_i} O_i^+-v_i\|_2
 \le 2\theta^k\|X\|_2/\sin\epsilon
\]
by Lemma~\ref{velocity} and $O_i^+=(a_iY_i-X_i^+)/b_i$.

For the reverse path start with the final pair and feed the outgoing
momenta back in reverse order, taking negative steps. Each step inverts
the corresponding forward flow with the same fixed $Y_i$. In particular
at the last node this recovers $(X_n^-,S_n^-)=(X_{n-1}^+,S_{n-1}^+)$.
Rotating the angle back by $h$ thus recovers the very same element
$Y_{n-1}$, and induction gives all the original $Y_i$. The outgoing
momenta form a free semicircular family free from the final pair and
$B$, since the whole change is an automorphism carrying the incoming
variables to the outgoing ones. Thus for the reverse past generated by
$B$, the final pair and the outgoing momenta at nodes strictly after
$i$, the same projection estimate applies to $O_i^-$.

Compare $Y_i$ with $w_i=w(t_i)$ for $w(t)=U^l_{\epsilon,t}(X)$.
The function $t\to V_{t,l}(w(t))$ is continuous on $[\epsilon,T]$.
Writing $\omega$ for its modulus of continuity in $L^2$, integration
gives
\[
 \|w_{i+1}-w_i-hV_{t_i,l}(w_i)\|_2\le h\omega(h)=o(h)
\]
uniformly in $i$ for fixed $\epsilon,l$. Put $d_i=\|w_i-Y_i\|_2$.
The difference $w_i-Y_i$ belongs to $L^2(\mathcal P_i)$, so that
the centered term $O_i^+-E_{\mathcal P_i}O_i^+$ is orthogonal to it.
Subtracting the increments and expanding the square now gives
\[
 d_{i+1}^2\le d_i^2+
 2h d_i\|V_{t_i,l}(w_i)-E_{\mathcal P_i}O_i^+\|_2+o(h).
\]
Indeed both increments are $O(h)$ in $L^2$, and the $d_i$ are
bounded for fixed $\epsilon,l$. Using the velocity and projection
estimates and $2uv\le u^2+v^2$, we obtain
\[
 d_{i+1}^2\le(1+c_6 h)d_i^2+
 c_6 h(\theta^{2l}+\theta^{2k}/\sin^2\epsilon)+o(h).
\]
Here $c_6$ is independent of $s,\epsilon,l,k,n$. The reverse comparison
starts the deterministic trajectory at $Y_n$ and uses the reverse
past and $O_i^-$. It has the same bounds, including uniformity of
the remainder in $n,k$ for fixed $\epsilon,l$. Indeed the trajectory
$U^l_{T,t}(Y_n)$ and its velocity are the images of $U^l_{T,t}(S)$
and its velocity under the isomorphism over $B$ taking $S$ to $Y_n$.
Their modulus of continuity is therefore independent of the subdivision.
Iterate the bounds with $k=n$ over $[\epsilon,T]$. The total
remainder tends to zero since $nh\le T$. The forward initial
error is at most $c\epsilon$, and the reverse initial error is zero.
In the reverse estimate add $\|Y_r-X\|_2$ at the end. This proves
both assertions.
\end{proof}

We can now separate $X$ from the coefficients. The reverse estimate
lets us recover $X$ without a uniform Lipschitz bound on the inverse flows.

\begin{thm}\label{transport}
Suppose $J(X)=K(X)$ relative to $B$ with $K$ as above. Assume that for
some $m>0$ we have
\[
 \langle K(z)-K(X),z-X\rangle_2\ge m\|z-X\|_2^2
\]
for every bounded self-adjoint $z\in\mathcal M$. Then there is a standard
semicircular $\xi$ free from $B$ with $W^*(B,\xi)=W^*(B,X)$. Suppose also
that $\gamma$ is a trace preserving involutive automorphism of $M$
with $\gamma(B)=B$ and $\gamma X=\sigma X$ for $\sigma=\pm1$.
Extend $\gamma$ to the extra free semicirculars by the same sign.
If $K(\sigma\gamma z)=\sigma\gamma K(z)$, we can take $\gamma \xi=\sigma \xi$.
\end{thm}
\begin{proof}
Put $\epsilon_l=T/2^l$ and $\xi_l=U^l_{\epsilon_l,T}(X)$. For each
$j$ start a path at $\epsilon_j$ with a subdivision containing
$\epsilon_1,\ldots,\epsilon_j$, possible since the angles are dyadic
multiples of $T$. By Lemma~\ref{rotatepath} we can choose it so fine
that its endpoint $Y^{(j)}$ satisfies
\[
 \max\big(\|\xi_l-Y^{(j)}\|_2,\ \|U^l_{T,\epsilon_l}(Y^{(j)})-X\|_2\big)
 \le c_7(\epsilon_l+\theta^l)+1/j
\]
simultaneously for $1\le l\le j$. Comparing any two $\xi_l$ with
a common endpoint shows that they are Cauchy in $L^2(W^*(B,X))$.
Taking $l=j$ shows that $Y^{(j)}$ has the same limit $\xi$. The
endpoints have norm $2$ and the law of $S$ over $B$, hence $\xi$ is
bounded with that law.

For fixed $l$, let $j\to\infty$ in the reverse estimate. Continuity gives
\[
 \|U^l_{T,\epsilon_l}(\xi)-X\|_2\le c_7(\epsilon_l+\theta^l).
\]
Since each inverse image belongs to $L^2(W^*(B,\xi))$, this gives
$X\in W^*(B,\xi)$. Finally $\sigma\gamma$ fixes the auxiliary momenta
and acts on the conditional equations by taking the input $y$ to
$\sigma\gamma y$. The velocity and the deterministic flows therefore
commute with $\sigma\gamma$. This fixes every $\xi_l$ and hence $\xi$,
as required.
\end{proof}

\section{The free complex sphere}

We apply Theorem~\ref{transport} to the radial variable. The
reciprocal term in Proposition~\ref{score} acts more strongly in
directions which decrease the radius. The following argument keeps
track of this asymmetry.

\begin{lem}\label{monotone}
For the normalization of Section~2 let $r_-=1/\|b\|$ and $r_+=\|r\|$.
The function
\[
 K_0(z)=N\Phi_x(z)-(N-1)z^{-1},\qquad r_-\,1\le z\le r_+\,1,
\]
admits an extension satisfying all the assumptions on $K$ in
Theorem~\ref{transport} at $r$ over $W^*(x)$, with $\sigma=1$
for the simultaneous sign change of the $s_i$.
\end{lem}
\begin{proof}
Put $\lambda=0.417$, $L=1.417$, $c=1-1/N$ and
$\kappa=r_+/r_-<3$. On the indicated interval set
$g=b^{1/2}(z-r)b^{1/2}$. By cyclicity
\[
 \frac1N\langle K_0(z)-K_0(r),z-r\rangle_2
 =\langle\Psi(g),g\rangle_2+c\tau(g^2(1+g)^{-1}).
\]
Write $g=P-Q$ with $P,Q$ its positive and negative parts.
Since $1+g\le\kappa 1$, the last term is bounded below by
$(c/\kappa)\|P\|_2^2+c\|Q\|_2^2$. For $0<t<1$ we have
\[
 \begin{split}
 \langle\Psi(g),g\rangle_2
 &=t\langle\Psi(P-Q/t),P-Q/t\rangle_2\\
 &\quad +(1-t)\langle\Psi(P),P\rangle_2
          +(1-1/t)\langle\Psi(Q),Q\rangle_2\\
 &\ge -t\lambda\|P\|_2^2-((L+\lambda)/t-L)\|Q\|_2^2 .
 \end{split}
\]
Indeed $\Psi$ preserves positivity and $-\lambda I\le\Psi\le LI$
by Lemma~\ref{twobounds}. Taking $t=0.772$ gives
$t\lambda=0.321924<31/96<c/\kappa$ and
$(L+\lambda)/t-L<0.959<c$. As
$\|z-r\|_2\le r_+\|g\|_2$, this proves the required estimate on the
interval, with some constant $m_0>0$.

For arbitrary self-adjoint $z$ cut its spectrum to $[r_-,r_+]$ by
$w=\min(r_+,\max(r_-,z))$. Take
\[
 K(z)=K_0(w)+A(z-w)
\]
for a sufficiently large scalar $A$. We have
$\tau((z-w)(w-r))\ge0$ by the bounds on $r$ and the signs of $z-w$
on the two complementary spectral projections. If $L_0$ is an
$L^2$ Lipschitz bound for $K_0$ on the interval, we therefore have
\[
 \langle K(z)-K(r),z-r\rangle_2
 \ge m_0\|w-r\|_2^2-L_0\|w-r\|_2\cdot\|z-w\|_2+A\|z-w\|_2^2.
\]
For $A>L_0^2/(4m_0)$ the right side dominates a positive multiple
of $\|z-r\|_2^2$. For the regularity conditions convolve the scalar
cutoff with positive smooth compactly supported approximate identities.
The resulting functions still have range in $[r_-,r_+]$ and Lipschitz
constant $1$, also in $L^2$ by joint spectral calculus for left and
right multiplication. Their reciprocals have Lipschitz constant at
most $r_-^{-2}$. The approximation conditions now follow from Section~4.
Finally the sign change fixes $r$ and commutes with $\Phi_x$.
\end{proof}

Why does the radius help with the complex sphere? Write
$B=W^*(x)$ and let $\gamma$ be the antipodal involution. Its
fixed algebra $A=W^*(x_i x_j)$ gives the projective space. If we
adjoin a free semicircular $\xi$ fixed by $\gamma$, then besides
$A$ and $\xi$ the fixed algebra contains
\[
 e\xi e,\qquad e=sgn(x_1),
\]
since $e$ changes sign. This gives a second free semicircular. We
will see that these generators exhaust the fixed algebra. Compressing
by a projection of trace $1/2$ then allows us to retain just one of
the two free variables. We write $F$ for the free group factor
\cite{openAI}.

\begin{thm}\label{complex}
For $N\ge32$ we have
\[
 L^\infty(S^{N-1}_{\mathbb R,+})*L(\mathbb Z)\simeq F .
\]
Taking fixed points under the antipodal involution on the sphere gives
\[
 L^\infty(P^{N-1}_+)*L(\mathbb Z)*L(\mathbb Z)\simeq F .
\]
Finally we have
\[
 L^\infty(S^{N-1}_{\mathbb C,+})\simeq F .
\]
The first isomorphism carries the antipodal involution, extended
by the identity on $L(\mathbb Z)$, to simultaneous negation of
$N$ free semicircular generators.
\end{thm}
\begin{proof}
By Proposition~\ref{score} and Lemma~\ref{monotone} we can apply
Theorem~\ref{transport} with $B=W^*(x)$ and $X=r$. Thus we have $M=W^*(B,\xi)$ for a standard semicircular $\xi$ free from $B$.
The involution $\gamma(s_i)=-s_i$ fixes $r$ by invariance and negates
the $x_i$, so that we may take $\gamma \xi=\xi$. Thus
\[
 W^*(x)*L(\mathbb Z)\simeq W^*(s_1,\ldots,s_N)\simeq L(F_N)
\]
with the asserted action on the semicirculars.

On the Gaussian side we can replace each $s_i$ by a Haar unitary
generating the same abelian algebra and sent to its negative by $\gamma$.
Map the positive and negative halves of the semicircular law to opposite
semicircles equivariantly. Thus $M^\gamma$ is the group algebra of
the even subgroup of $F_N$, free of rank $2N-1$ by the Schreier formula.
On the sphere side $e$ is a symmetry by atomlessness \cite{bcz}. Since $A=B^\gamma$,
we have $B=A+Ae$ and
\[
 M^\gamma=W^*(A,\xi,e\xi e)\simeq A*L(\mathbb Z)*L(\mathbb Z).
\]
Indeed push the $e$'s to the right in every word, using $eAe=A$.
An even word has no final $e$. For freeness, expand a reduced centered
word from the $3$ algebras. Between successive centered letters from
$W^*(\xi)$ the intervening factors are either centered in $A$, their
conjugates by $e$, or odd in $B$. They are all centered. Freeness
of $\xi$ from $B$ gives trace zero. This identifies the second free
product with $L(F_{2N-1})$.

We now compress to retain just one copy of $L(\mathbb Z)$.
The connection between compression and free dimension goes back
to Dykema \cite{dykfree,dyk}. For the compression of a free product
with a free group factor see Shlyakhtenko \cite{shlyamp} and Dykema
and Radulescu \cite{dr}. We give the matrix argument here, including
the case of a single diffuse abelian component. Take matrix units $e_{ij}$
of size $2$ in the $II_1$ factor $A$ \cite{zoo}. In the corner at
$f=e_{11}$, each free standard semicircular $\xi$ gives $4$ standard
semicirculars free from $fAf$. Indeed put $\xi_{ij}=\sqrt2\,e_{1i}\xi e_{j1}$.
With $\tau_f=2\tau$ on the corner, we have
\[
 E_A(\xi_{ij}a \xi_{kl})=\delta_{il}\delta_{jk}\tau_f(a)f
 \qquad(a\in fAf).
\]
The free Wick formula with coefficients in $A$ gives this covariance
at every innermost pair, with zero covariance between different copies.
The $2$ diagonal entries and $\sqrt2$ times the real and imaginary parts
of $\xi_{12}$ give the stated system. Inserting matrix units between
letters proves generation. Thus the corners of $A*L(\mathbb Z)$ and
$A*L(F_2)$ are respectively $fAf*L(F_4)$ and $fAf*L(F_8)$.

This is where we use the isomorphism theorem of OpenAI
\cite{openAI}, see also Shlyakhtenko \cite{shly}. The free groups on
$2,3,\ldots$ generators give isomorphic von Neumann algebras. In
particular we can identify $L(F_4)$ with $L(F_8)$, keeping $fAf$
fixed. Restoring the matrix units gives an isomorphism of the full
algebras. Thus $A*L(\mathbb Z)$ is itself a free group factor.

Finally $y_i=z x_i$ in the free complexification, with $z$ free Haar.
The products $y_i^*y_j=x_i x_j$ recover $A$, and the polar unitary
$ze$ of $y_1$ is Haar free from $B$. Since $y_i=(ze)(e x_i)$ this gives
$L^\infty(S^{N-1}_{\mathbb C,+})\simeq L(\mathbb Z)*A$ as in
\cite{zoo} and proves the last assertion.
\end{proof}

\section{Normalizing the first coordinates}

We now separate the last coordinate $t$ of the real sphere. The row
obtained by deleting $t$ has sum of squares $1-t^2$. Normalizing
this shorter row will produce a real sphere with one fewer coordinate.
We work directly in
$M=L^\infty(S^{N-1}_{\mathbb R,+})$, with its coordinate row $x$,
and assume $N\ge64$ throughout Sections~6-8. Write
$\Pi(h)=\tau(h)1$. Put
\[
 C_q h=q^{1/2}h q^{1/2},\qquad
 \Phi_v(h)=\sum_i v_i h v_i,\qquad \Omega_v=\sum_i v_i\otimes v_i^{opp}.
\]
Here $q$ is a positive invertible operator and $C_q$ has no scalar
factor. The spherical harmonics of degree $k$ are the polynomials
in $x$ of degree at most $k$ orthogonal to the lower degrees in
$L^2(M)$. We write $P_k$ for the projection onto this space and
use the norms
\[
 |z|=\sum_k w_k\|P_k z\|_2,\qquad
 |Z|=\sum_{k,l}w_k w_l\|(P_k\otimes P_l)Z\|_2,\qquad
 w_0=1,\quad w_k=1.001(k+1)\quad(k\ge1)
\]
on the sphere and on its tensor product with the opposite algebra.
The tensor norm uses the joint Hilbert space norm in each bidegree.
We reserve the notation $|\cdot|$ for these norms. For maps on harmonic
series we use the induced norm, and for spatial tensors we indicate
the operator norm by a subscript when needed.

\begin{lem}\label{harmonicnorm}
Both norms are submultiplicative and dominate operator norm.
In the first norm and on $L^2(M*L(F_\infty))$ we have
$\|\Phi_x-\Pi\|<0.287$. Also $\|\Omega_x\|_{\rm spatial}<0.287$.
\end{lem}
\begin{proof}
We recall the harmonic description from \cite{magic}. Write $V=\mathbb C^N$,
$\eta=\sum_i e_i\otimes e_i$, and let $f_k$ project $V^{\otimes k}$
onto the common kernel $H_k$ of all adjacent contractions by $\eta^*$.
Put $d_k=\dim H_k$, so $d_0=1$, $d_1=N$,
$d_{k+1}=Nd_k-d_{k-1}$. On $H_j\otimes V$ the defect of the
projection $f_{j+1}$ satisfies
\[
 \|(1-f_{j+1})\xi\|^2
 =\frac{d_{j-1}}{d_j}\|(1_{j-1}\otimes\eta^*)\xi\|^2,
 \qquad d_j/d_{j-1}\ge N-1 .
\]
Here $1_j$ denotes the identity on $j$ places. To see the coefficient,
let $A_j$ contract the last $2$ letters on $H_j\otimes V$, with
values in $H_{j-1}$. Its adjoint inserts $\eta$ and projects the
first $j$ places onto $H_j$. We have $A_1 A_1^*=N I$. If
$A_j A_j^*=\alpha_j I$, the projection on $H_j\otimes V$ with
range $H_{j+1}$ is $I-\alpha_j^{-1}A_j^*A_j$. Inserting this
in $A_{j+1}A_{j+1}^*$ gives $\alpha_{j+1}=N-\alpha_j^{-1}$.
Indeed, after insertion of $\eta$, contracting the pair across
the join transfers the last letter to the new end, an isometry.
Thus $\alpha_j=d_j/d_{j-1}$, proving the formula. Its reflection
holds on $V\otimes H_j$.

The $H_k$ carry mutually inequivalent
irreducible representations $u^{(k)}$ of $O_N^+$. Indeed, compressing
the noncrossing pairings between two rows by these projections
leaves only the identity pairing in equal lengths. The map
\[
 \xi\to p_\xi=\sum_{i_1,\ldots,i_k}\xi_{i_1\cdots i_k}
 x_{i_1}\cdots x_{i_k}
\]
identifies $H_k$ with the harmonics of degree $k$. Indeed the
orthogonal complement of $H_k$ is spanned by tensors with an adjacent
$\eta$, which reduce to lower degrees by the sphere relation.
For $\xi\in H_k$ the displayed polynomial is a coefficient of
$u^{(k)}$ with row vector $f_k e_1^{\otimes k}$, hence orthogonal
to all the lower degrees. By Schur orthogonality
$\|p_\xi\|_2^2=b_k\|\xi\|^2$, where
$b_k=\|f_k e_1^{\otimes k}\|^2/d_k$. The numerator is
positive, since $(e_1+i e_2)^{\otimes k}$ belongs to $H_k$ and has
inner product one with $e_1^{\otimes k}$. Thus the unitary identification
uses coefficients of $u^{(k)}$ with a fixed unit row vector
$f_k e_1^{\otimes k}/\|f_k e_1^{\otimes k}\|$ and multiplier $\sqrt{d_k}$.

We give the product estimate with its constant. For fixed $k,l$
let $0\le p\le\min(k,l)$ and write $k=r+p$, $l=s+p$, $m=r+s$.
Let $U_p$ be the invariant tensor of $H_p\otimes H_p$
obtained by summing an orthonormal basis tensored with its reversed
conjugate. The intertwiner
\[
 W=(f_k\otimes f_l)(1_r\otimes U_p\otimes 1_s)|_{H_m}
\]
satisfies
\[
 W^*W\ge d_p\left(1-\frac{2}{N(N-2/(N-1))}\right)I.
\]
Indeed, assuming $r,p\ge1$, inside $H_r\otimes H_p$ the kernel of the contraction
$A$ at the join is $H_{r+p}$. We have
$AA^*\ge (N-2/(N-1))I$ on $H_{r-1}\otimes H_{p-1}$.
In fact, to apply $A^*$ to a unit vector, insert $\eta$ between
the blocks, giving squared norm $N$, then project onto $H_r$ and
$H_p$. Each projection loses at most $1/(N-1)$ in squared norm
by the defect formula, again by transfer of one letter. These
projections commute, so their losses can be added. In particular
the projection onto the orthogonal complement of the kernel of $A$
within $H_r\otimes H_p$ satisfies
\[
 A^*(AA^*)^{-1}A\le\frac{A^*A}{N-2/(N-1)} .
\]
Now insert $U_p$ into a unit vector in $H_m$, giving squared norm
$d_p$. The contraction at either join has squared norm $d_p/N$.
Indeed the partial trace of $U_p U_p^*$ onto a single end letter
is a scalar by classical orthogonal invariance and has trace $d_p$.
Each join therefore costs at most $(d_p/N)/(N-2/(N-1))$ in squared
norm. Adding the losses proves the estimate, with zero loss at an
absent join.

By irreducibility $W^*W=\|W\|^2 I$. The isometries $W/\|W\|$ for
different values of $p$ have orthogonal ranges and exhaust
$H_k\otimes H_l$, since the dimension recurrence gives
$\sum_p d_{k+l-2p}=d_k d_l$.
The adjoint $W^*$ on a product of vectors is a partial contraction
followed by $f_m$, of norm at most the product of their norms.
Indeed $U_p$ pairs the last $p$ letters
of one vector with the first $p$ of the other by an antiunitary
on $H_p$. View the vectors as Hilbert-Schmidt matrices and bound
the Hilbert-Schmidt norm of their product by the product of their
Hilbert-Schmidt norms.

Take harmonics $z,z'$ in degrees $k,l$. In the unitary identification
above let their unit row vectors be $v_k,v_l$ and their column
vectors be $\xi,\xi'$, of norms $\|z\|_2,\|z'\|_2$. Their product
is a coefficient of $u^{(k)}\otimes u^{(l)}$ with multiplier
$\sqrt{d_kd_l}$. Projecting to the summand $H_m$ amounts to applying
$W^*/\|W\|$ on both vectors $v_k\otimes v_l$ and $\xi\otimes\xi'$.
Consequently Schur orthogonality gives
\[
 \begin{split}
 \|P_m(zz')\|_2
 &=\frac{\sqrt{d_kd_l/d_m}}{\|W\|^2}
   \|W^*(v_k\otimes v_l)\|\cdot\|W^*(\xi\otimes\xi')\|\\
 &\le\frac{\sqrt{d_kd_l/d_m}}{\|W\|^2}\|z\|_2\cdot\|z'\|_2
 \le 1.001\|z\|_2\cdot\|z'\|_2 .
 \end{split}
\]
For the last inequality write $\sigma+\sigma^{-1}=N$, $0<\sigma<1$.
Then $d_j=\sigma^{-j}(1-\sigma^{2j+2})/(1-\sigma^2)$ and
$\sqrt{d_kd_l/d_m}/d_p\le(1-\sigma^2)^{-1}$.
For $N\ge64$ the product of $(1-\sigma^2)^{-1}$ with
$(1-2/(N(N-2/(N-1))))^{-1}$ is less than $1.001$.
For a scalar factor we can take constant $1$. For tensors the
constants multiply. Indeed on a pair of homogeneous bidegrees the
row vectors are again fixed. The $2$ contractions of the joint
column tensors are a single partial contraction after permuting
the legs, with the order reversed on the opposite leg. This gives
the same Hilbert-Schmidt estimate without having to decompose a
joint column into simple tensors.

For $k,l\ge1$ the sum of the weighted bounds costs at most
\[
 1.001\sum_{p=0}^{\min(k,l)} w_{k+l-2p}
 \le 1.001^2 (k+1)(l+1)=w_k w_l.
\]
This follows by summing $k+l-2p+1$, and the scalar case is exact.
Summing on both legs gives the tensor estimate. Since taking the
adjoint preserves degrees, we have
$\|(z^*z)^n\|_2^{1/(2n)}\le |z|$. Passing to the limit gives
operator norm domination, also on the tensor product. The resulting
maps on the completions are injective, since $L^2$ convergence
recovers each homogeneous coefficient.

Under the unitary identification, left and right multiplication by
$x_i$ have the form $X_i+X_i^*$ and $Y_i+Y_i^*$, with
\[
 X_i\xi=\sqrt{b_{k+1}/b_k}\,f_{k+1}(e_i\otimes\xi),\qquad
 Y_i\xi=\sqrt{b_{k+1}/b_k}\,f_{k+1}(\xi\otimes e_i)
 \qquad(\xi\in H_k).
\]
Indeed these are the highest degree terms and the only other possible
degree is $k-1$. The multipliers are at most $1/\sqrt{N-1}$ since
$f_{k+1}\le 1\otimes f_k$ and $d_{k+1}/d_k\ge N-1$.
On $H_k$, $k\ge1$, the doubly raising part of
$\Phi_x$ has norm at most $\sqrt N/(N-1)$, by inserting
$\sum_i e_i\otimes\xi\otimes e_i$ and projecting. The lowering part
is its adjoint. The mixed sum $\sum_i X_iY_i^*$ takes the last
letter to the first place and projects back onto $H_k$, with
multiplier $b_k/b_{k-1}$. For $\sum_i X_i^*Y_i$ we have to pair
$f_{k+1}(e_i\otimes\zeta)$ with $f_{k+1}(\xi\otimes e_i)$ and sum
over $i$, with multiplier $b_{k+1}/b_k$. Without projections this
again gives a rotation. Before applying the multiplier the error
for unit inputs is bounded by $1/(N-1)$ by Cauchy-Schwarz, since
$\sum_i\|(1-f_{k+1})(e_i\otimes\zeta)\|^2\le1/(N-1)$ by the
defect formula, and likewise on the right. Thus
\[
 \|\Phi_x-\Pi\|\le\frac{2\sqrt N+2+1/(N-1)}{N-1}<0.287 .
\]
On $L^2(M)$ use the four degree shifts separately. For the weighted
norm use $w_{k+2}+w_{k-2}\le2w_k$ with the missing term omitted
at $k=1$, and $\Phi_x(1)=1$. On separate tensor legs the doubly
raising and lowering estimates are unchanged, and each mixed sum
is a compressed transfer of one letter, of norm at most $1/(N-1)$.
This gives the spatial estimate, hence also the estimate on the
orthogonal complement of $L^2(M)$ in the free extension, which by
the reduced word decomposition is a sum of coarse $M$-bimodules.
\end{proof}

We shall also need the estimates with the last coordinate omitted.
Write $x=(a,t)$ with $t=x_N$. For $\Phi_a$ all the preceding
degree estimates hold with the sum restricted to $i<N$. The
insertion norm now involves $\sqrt{N-1}$, the rotations have a
coordinate projection on the letter moved, and the defect sums
can only decrease. Put
\[
 \gamma=\frac{2}{\sqrt{N-1}}+\frac{2+1/(N-1)}{N-1}<0.285 .
\]
This bounds $\|\Omega_a\|_{\rm spatial}$ and the norm of the
compression of $\Phi_a$ to centered vectors in $L^2(M)$.
It also bounds $\|\Phi_a-\Pi\|$ in harmonic norm. Indeed on positive
degrees the previous weighted calculation includes the lowering term
from degree $2$ to the scalars, and on constants the error is $-t^2$,
of norm at most $4.009/N$ since $|t|=2.002/\sqrt N$.
On $L^2(M)$ the scalar diagonal entry of $\Phi_a$ is $(N-1)/N$
and its off-diagonal block has norm at most
$\|t^2\|_2\le2.002/N$. Completing the square gives
\[
 \Phi_a\ge-\left(0.285+\frac{4.009}{N(N-1)}\right)I.
\]
The spatial estimate extends this inequality to the free extension.

\begin{lem}\label{secondscaling}
There is a positive invertible $q$ such that
\[
 a=C_q y,\qquad \sum_{i<N}y_i^2=1,\qquad
 G(q)=C_q\Phi_y(q)=1-t^2.
\]
Here $y$ denotes a real row with the sphere law on $N-1$ coordinates and
$W^*(y,t)=M$. We have
\[
 |q-1|\le5.31/N,\qquad
 |\Omega_y|<0.597,\qquad \|\Omega_y\|_{\rm spatial}<0.341 .
\]
Moreover $\Phi_y$ is a contraction in harmonic norm and
$-0.341I\le\Phi_y\le I$ on $L^2$ of the free extension.
\end{lem}
\begin{proof}
Solve $q=\Phi_a(q^{-1})$ by writing $q=1+h$ and iterating
\[
 h\ \to\ (I+\Pi)^{-1}
 \left(-t^2-(\Phi_a-\Pi)h+\Phi_a(h^2(1+h)^{-1})\right).
\]
In harmonic norm $(I+\Pi)^{-1}$ halves the constant term and
preserves the rest. Applied to $t^2$ this gives a bound $3.509/N$,
since $\tau(t^2)=1/N$. Also $(I+\Pi)^{-1}\Phi_x$ has norm at most
$1/2$ by Lemma~\ref{harmonicnorm}. Hence
$\|(I+\Pi)^{-1}\Phi_a\|\le1/2+4.009/N<0.563$.
The ball $|h|\le5.31/N$ is preserved since
\[
 3.509+0.285(5.31)+0.563(5.31)^2/(64-5.31)<5.31 .
\]
As $5.31/N<0.0835$, the Lipschitz constant is bounded by
$0.285+0.563(0.9165^{-2}-1)<0.4$.
Starting at $h=0$ gives a self-adjoint fixed point and
$q=1+h>0$ invertible in $W^*(a)$, since $t^2=1-\sum_{i<N}a_i^2$.
Under the free orthogonal group on the first $N-1$ letters, each
iterate is invariant, since $\Phi_a$ preserves invariant elements.
Thus $y=C_q^{-1}a$ transforms as a row. Its sum of squares is
$C_q^{-1}\Phi_a(q^{-1})=1$, so the invariant law is the real
sphere law by the moment argument of Section~2. Conversely the
sum of squares of $a=C_q y$ gives $G(q)=1-t^2$.

We have $\Phi_y=C_q^{-1}\Phi_a C_q^{-1}$ and
$\|\Phi_a\|\le1+4.009/N<1.063$ in harmonic norm. Expanding
the inverse square roots around $1$ gives
\[
 \|\Phi_y-\Pi\|\le0.285+1.063(0.9165^{-2}-1)<1 .
\]
Since $\Phi_y$ is unital and trace preserving, additivity of scalar
and centered norms gives contractivity. The two tensor bounds follow
by multiplying those for $\Omega_a$ by $0.9165^{-2}$, using
$|\Omega_a|\le4.009/\sqrt N$ by orthogonality in bidegree $(1,1)$.
The lower bound on $L^2$ follows by congruence from the preceding
bound on $\Phi_a$, and the upper bound by unitality and trace
preservation. For generation one can recover $q$ from $G(q)=1-t^2$
by the contractive iteration in Section~8. This gives $W^*(y,t)=M$,
since $q$ was constructed in $W^*(a)$.
\end{proof}

\section{Differentiating the last coordinate}

To vary $t$ keeping the shorter row $y$ fixed we must vary $q$
as well, since $G(q)=1-t^2$. The resulting vector field on the
original sphere is tangent. We first prove the integration by
parts formula needed for such fields.

Write $T_v h=\sum_i(v_i h_i+h_i v_i)$, so $T_x$ is the row of
derivatives of the sphere relation. In matrices over
$M\bar\otimes M^{opp}$ put
\[
 P=I-T_x^*(T_x T_x^*)^{-1}T_x,\qquad
 T_xT_x^*=2(I+\Omega_x).
\]
The inverse exists by Lemma~\ref{harmonicnorm}. Thus $P$ projects
onto the kernel of $T_x$, and cyclicity gives $Tr(P)=N-1$, with
the unnormalized matrix trace convention of Section~3.

A vector of polynomials in formal self-adjoint letters gives a pair
$(F,J_x F)$ by evaluating the polynomials and their free Jacobian
at $x$. We also allow limits of such pairs in operator norm for
the values and spatial norm for the Jacobians. This convention
keeps track of the chosen expressions. For instance the relation
$\sum_i x_i^2-1$ gives the pair $(0,T_x)$, whose derivative vanishes
after multiplication on the right by $P$.

\begin{lem}\label{sphereparts}
For these pairs we have
\[
 Tr((J_x F)P)=(N-1)\sum_i\tau(x_i F_i).
\]
If $T_x F=0$ and $T_x J_x F=-T_F$, then $Tr(J_x F)=0$.
\end{lem}
\begin{proof}
By linearity and continuity it suffices for the first formula to take
\[
 F_i=\sum_{j_1,\ldots,j_k} c_{i j_1\cdots j_k}
 x_{j_1}\cdots x_{j_k}.
\]
Each side is a linear functional of $c$. We claim that its coefficient
tensor belongs to the span of the noncrossing pairings of $k+1$
points in the order $i,j_1,\ldots,j_k$. This is the moment formula
on the right. For $Tr(J_x F)$ a differentiated letter is paired with
$i$ by the matrix trace, leaving $2$ arcs on which to apply the
moment formula separately.

For the other term, cycle the rectangular factors to get
\[
 Tr((J_x F)(I-P))=\frac12 Tr\big((1+\Omega_x)^{-1}
                  T_x (J_x F) T_x^*\big).
\]
Expand the inverse in powers of $\Omega_x$. A marked occurrence
$U x_j V$ in $F_i$ contributes in degree $l$ a multiple of
\[
 Tr\big(\Omega_x^l (T_x)_i (U\otimes V^{opp})(T_x)_j\big).
\]
Expanding $(T_x)_i=x_i\otimes 1+1\otimes x_i^{opp}$ and similarly
for $j$, the $4$ terms are
\[
 \sum_{a_1,\ldots,a_l}
 \tau(x_{a_1}\cdots x_{a_l}U')\,\tau(V'x_{a_l}\cdots x_{a_1}),
\]
where the complementary arcs $(U',V')$ are
\[
 (x_i U x_j,V),\qquad (x_i U,x_j V),\qquad
 (U x_j,V x_i),\qquad (U,x_j V x_i).
\]
In each trace draw a noncrossing pairing on a disc. Glue the
boundary segments carrying the $l$ common indices. They have opposite
orders because of the opposite algebra on the second leg. Each path
then pairs $2$ of the original points, and each closed loop contributes
a factor $N$ on summing its index. The surviving paths are disjoint
and the external points retain the original cyclic order. This proves
the claim term by term, hence for the norm convergent series since
the span is finite dimensional.

It now suffices to test the identity on the pairing tensors themselves,
which are real and span the space containing both coefficient tensors.
For such a $c$, the point $i$ has a partner among the letters in
$F_i$. All other letters can be removed in adjacent pairs using
$\sum_j x_j^2=1$, leaving $F_i=x_i$. In the differentiated word
a derivative hitting a removed pair contributes a multiple on the
left of $T_x$, which vanishes upon right multiplication by $P$.
Consequently $(J_x F)P=P$, and both sides equal $N-1$.

Under the tangency hypotheses we have
$2\sum_i\tau(x_i F_i)=\tau(T_x F)=0$. It remains to compute the
normal contribution, which now reads
\[
 Tr((J_x F)(I-P))=-\frac12 Tr((1+\Omega_x)^{-1}T_F T_x^*).
\]
In each power of $\Omega_x$ the terms with $F_i,x_i$ on one leg
give a scalar times $\sum_i\tau(x_i F_i)$. Indeed the partial trace
of the power is scalar by successive adjacent contractions. For
terms on opposite legs, cycle the trace to put $F_i$ first. Its
coefficient is then of the form
\[
 \sum_{a_1,\ldots,a_l}x_{a_1}\cdots x_{a_l}
 \tau(x_{a_l}\cdots x_{a_1}x_i).
\]
As in the pairing test, each noncrossing pairing in this moment
leaves a single $x_i$ after the other letters are contracted.
The coefficient is thus a common scalar times $x_i$. Hence the normal
contribution vanishes as well.
\end{proof}

We apply the lemma to a variation of the last coordinate. Keeping
$y$ fixed, put $B=G'(q)$ and
\[
 \Lambda(q)=Tr(\log B).
\]
In this expression $B$ is a spatial tensor and the logarithm is
given by its series about the identity. Lemma~\ref{qbounds} below
justifies the convergence and differentiation of this series.
The functional is real, since the conjugate-linear automorphism
$a\otimes b^{opp}\to b^*\otimes(a^*)^{opp}$ fixes $B$ and conjugates
the trace. We use $D_q\Lambda$ for the gradient against $\tau$, so
\[
 \tau((D_q\Lambda)K)=Tr(B^{-1}B'[K]).
\]
This follows by cycling the differentiated factors under the trace.
For solving equations on actual elements, we use $B$ as the
derivative acting on harmonic series or on $L^2$. The inverses on
these spaces are obtained separately in the proof.

\begin{lem}\label{angularscore}
In the preceding realization the conjugate variable of $t$ relative
to $W^*(y)$ is
\[
 J_t=(N-2)t+tZ+Z t,\qquad
 Z=(B^*)^{-1}\left((N-2)C_q^{-1}(t^2)-D_q\Lambda\right),
\]
where $B^*$ acts on $L^2$ by the adjoint of the derivative of $G$.
\end{lem}
\begin{proof}
For a self-adjoint polynomial $H=H(y,t)$, let $K$ solve
$BK=-T_t H$, where $T_t H=tH+Ht$. Put
\[
 V_q h=C'_q[h]y,\qquad F=(V_q K,H).
\]
The identity $\sum_{i<N}(C_q y_i)^2=G(q)$ gives $T_a V_q=B$
by differentiation at fixed $y$. Hence $T_x F=0$. We verify that
the construction also gives the differentiated tangency identity
of Lemma~\ref{sphereparts}.

First we choose pairs for $q,y$. Products of pairs obey the product
rule by continuity, as do the binomial series about $1$ below,
since the first derivatives of their terms introduce at most a
linear factor in the degree. Rewrite the iteration in Section~6 as
\[
 q'=q-(I+\Pi)^{-1}(q-\Phi_a(q^{-1})).
\]
In forming polynomial pairs we take every evaluated trace as a
scalar coefficient. Thus $(I+\Pi)^{-1}=I-\Pi/2$ acts as the
identity on the derivative part of a pair. With $J$ denoting
the Jacobian in $(a,t)$, the step on Jacobians is
\[
 Jq'=\left(k\to\sum_{i<N}(k_i q^{-1}a_i+a_i q^{-1} k_i)\right)
 -\Omega_a(q^{-1}\otimes(q^{-1})^{opp})Jq .
\]
The coefficient of $Jq$ has spatial norm less than $0.341$ at
every step by Lemma~\ref{secondscaling} and its proof. Both this
coefficient and the first term converge. An affine recursion with
these properties converges to the fixed point of the limiting
recursion, by subtracting that point and summing the resulting
geometric bound. Consequently $q-\Phi_a(q^{-1})$ has pair $(0,0)$.
So does $\sum_{i<N}y_i^2-1$, since this equals
$C_q^{-1}(\Phi_a(q^{-1})-q)$. Both $q$ and $y$ have zero derivative
in the last variable.

Next iterate $K'=K-(I+\Pi)^{-1}(BK+T_t H)$ starting at zero.
By Lemma~\ref{qbounds}, the harmonic norm of $B-I-\Pi$ is less
than $0.474$. Thus the linear part $-(I+\Pi)^{-1}(B-I-\Pi)$ is a
contraction. On Jacobians the coefficient of $JK$ is $I-B$,
of spatial norm less than $0.463$. All other terms converge by
the product rule, since $K$ converges in harmonic norm and the pairs
for the coefficients have already been constructed. The same
recursion argument gives the pair $(0,0)$ for $BK+T_t H$.
Since $T_a V_q=B$ is an identity of expressions, $T_x F$ also has
pair $(0,0)$. Differentiating gives $T_x J_x F=-T_F$, and therefore
$Tr(J_x F)=0$. In these computations the inverse of $B$ in the
spatial algebra is used only on Jacobians and in tensor traces.

We compute the first $N-1$ diagonal entries of $J_x F$ together.
Write $R=J_a q$ and $Y=J_a y$. The differentiated identities
$a=C_q y$ and $\sum_{i<N}y_i^2=1$ give
\[
 I=C_q Y+V_q R,\qquad T_y Y=0,\qquad
 W=T_y C_q^{-1}V_q=(I+\Omega_y)C_q^{-1}.
\]
The last formula is the square root calculation in Section~3.
Thus $W$ is invertible by Lemma~\ref{secondscaling}, and
\[
 R=W^{-1}T_y C_q^{-1},\qquad R V_q=I,\qquad YV_q=0.
\]
Use a dot for variation of $q$ along $K$ at fixed $y,t$.
By symmetry of the second derivative of $C_q$,
$J_a(V_q K)=\dot C_q Y+\dot V_q R+V_q J_a K$. Substituting for
$Y$ and cycling as in Proposition~\ref{score} gives
\[
 \begin{split}
 Tr(J_a(V_q K))
 &=(N-1)\,Tr(\dot C_q C_q^{-1})
   +Tr(W^{-1}\dot W)+Tr(J_a K\,V_q)\\
 &=(N-2)\tau(q^{-1}K)+Tr(J_a K\,V_q).
 \end{split}
\]
Indeed $\dot W=-W\dot C_q C_q^{-1}$. To evaluate the last term,
differentiate $BK=-T_t H$ in $a$ and compose on the right with
$V_q$. Since $R V_q=I$ and $YV_q=0$, the variation on the right
side is zero, while the variation of $B$ on the left contributes
$h\to B'[h]K=B'[K]h$ by symmetry of $G''$. Hence
\[
 J_a K\,V_q=-B^{-1}B'[K],\qquad
 Tr(J_a K\,V_q)=-\tau((D_q\Lambda)K).
\]
The remaining diagonal entry of $J_x F$ is $\partial_t H$ at
fixed $y$. Using $Tr(J_x F)=0$ we obtain
\[
 Tr(\partial_t H)=-\tau\big(((N-2)q^{-1}-D_q\Lambda)K\big).
\]

On $L^2$, the bound $\|I-B/2\|_{2\to2}<1$ from Lemma~\ref{qbounds}
gives invertibility of $B$ and its adjoint. This inverse gives the
same solution $K$ by uniqueness. Since $\Phi_y$ is self-adjoint,
differentiating $\tau(G(q))=\tau(q\Phi_y(q))$ gives $B^*1=2\Phi_y(q)$.
Also $q^{-1}-\Phi_y(q)=C_q^{-1}(t^2)$ by the defining relation for
$G(q)$. Thus
\[
 (B^*)^{-1}\big((N-2)q^{-1}-D_q\Lambda\big)=\frac{N-2}{2}\,1+Z .
\]
Substituting $BK=-tH-Ht$ and cycling gives
$Tr(\partial_t H)=\tau(((N-2)t+tZ+Z t)H)$. Linearity and bounded
strong approximation in the coefficient algebra give the claimed
conjugate variable.
\end{proof}

As a check, replace the tensor derivatives by ordinary derivatives in
the scalar calculation. Then $G(q)=q^2=1-t^2$,
$B=2q$ and $D_q\Lambda=1/q$. The expression for $J_t$ becomes
$(N-3)t/(1-t^2)$, the negative logarithmic derivative of the
classical latitude density proportional to $(1-t^2)^{(N-3)/2}$.

\section{The real and projective spheres}

We next give all the bounds required for implicit differentiation and
for the uniform approximations of $J_t$. They also justify the
constructions used in Lemmas~\ref{secondscaling} and \ref{angularscore}.

\begin{lem}\label{qbounds}
Put $c=0.479$. On $\|q-1\|\le0.0835$ we have
\[
 \|B-I\|_{\rm spatial}<0.463,\qquad
 \|I-B/2\|_{2\to2}\le1-c/2 .
\]
The gradient $D_q\Lambda$ has operator norm at most $5.08$ and $L^2$
Lipschitz constant $13.8$. At the actual input
\[
 |B-I|<0.638,\quad
 \max(\|B-I-\Pi\|,\|B^*-I-\Pi\|)<0.474,\quad |D_q\Lambda|<5.08 ,
\]
where the map norms in this line are for the harmonic norm.
\end{lem}
\begin{proof}
The majorant series for the square root at $1$
is $2-\sqrt{1-u}$ for $u=\|q-1\|$. Applying the product rule to
its square at $u=0.0835$ bounds $C_q$ and its first $3$ derivatives
by $1.088,1.09,1.141,1.87$, respectively. Use the identities
\[
 G(q)=q+C_q\Phi_y(q-1),\qquad B=I+C_q\Phi_y+J,\qquad
 J[h]=C_q'[h]\Phi_y(q-1).
\]
The map $\Phi_y$ is a contraction in operator norm and in $L^2$,
being unital, trace preserving and completely positive. It is also
a contraction in harmonic norm by Lemma~\ref{secondscaling}.
The bounds for $J$ and $C_q-I$ are $1.09(0.0835)$ and $0.088$
in the indicated norms, including their adjoints as maps. Thus
\[
 \|B-I\|_{\rm spatial}\le1.088(0.341)+1.09(0.0835)<0.463 .
\]
On $L^2$ the left and right multiplications by $q^{1/2}$ are
commuting positive operators. Their product $C_q$ has spectrum in
$[1-0.0835,1+0.0835]$, so $\|I-C_q\|_{2\to2}\le0.0835$.
Using the lower bound on $\Phi_y$ in Lemma~\ref{secondscaling} gives
\[
 \begin{split}
 \|2I-B\|_{2\to2}
 &\le\|I-\Phi_y\|_{2\to2}+\|(I-C_q)\Phi_y\|_{2\to2}+\|J\|_{2\to2}\\
 &\le1.341+0.0835+1.09(0.0835)=1.515515<1.521=2-c .
 \end{split}
\]
At the actual input $C_q\Phi_y=\Phi_a C_q^{-1}$, so
\[
 \begin{split}
 |B-I|&\le4.009/(0.9165\sqrt N)+1.09(0.0835)<0.638,\\
 \|B-I-\Pi\|&\le0.285+1.063(0.9165^{-1}-1)+1.09(0.0835)<0.474 .
 \end{split}
\]
The latter bound is unchanged on reversing the order for the adjoint.

The bound on $G''$ with one $L^2$ direction is
$2(1.09)+0.0835(1.141)<2.28$, also for the variation of $B^*$
applied to an operator norm bounded input of norm one. Indeed
the adjoint reverses multiplication factors and uses $\Phi_y^*=\Phi_y$.
With one direction left open as a spatial tensor, the bounds on $G''$
and $G'''$ are respectively
\[
 1.09(1+0.341)+0.0835(1.141)<1.56,\qquad
 1.141(2+0.341)+0.0835(1.87)<2.83 .
\]
The open direction occurs either in a multiplication or through
$\Omega_y$, giving the factor $0.341$ in the latter case. At the
actual input the harmonic tensor bound for $G''$ is
$1.09(1+0.597)+0.0835(1.141)<1.837$.

To compute $D_q\Lambda$ use $Tr B^{-1} B'[h]$. Each occurrence of $h$
is on a single leg, possibly through $\Phi_y$. Rotate to that leg
and take the partial trace, then apply $\Phi_y$ when required.
These operations are contractions in the indicated norms. Thus
$|D_q\Lambda|<1.837/0.362<5.08$ at the actual input, with operator
norm bound $1.56/0.537$ throughout. Differencing one factor at a
time gives the $L^2$ Lipschitz bound
\[
 \frac{2.83}{0.537}+\frac{1.56^2}{0.537^2}<13.8 .
\]
Indeed the new direction is measured in $L^2$ on a single leg,
and the derivative of the inverse gives the second term. More explicitly,
the new direction is bounded in the tensor $L^2$ norm by its $L^2$
norm on the single leg. Multiplication by the other factors costs
their spatial norms, and partial trace has $L^2$ norm one.
All the series converge absolutely with the indicated derivatives.
\end{proof}

We apply Theorem~\ref{transport} to the last coordinate. To obtain
the required lower bound we will use the monotonicity of the scalar
cutoffs in the iteration for $Z$.

\begin{thm}\label{realconclusion}
For $N\ge64$ we have
\[
 \begin{split}
 L^\infty(S^{N-1}_{\mathbb R,+})&\simeq L(F_{N-1}),\\
 L^\infty(P^{N-1}_+)&\simeq L(F_{2N-3}),\\
 L^\infty(S^{N-1}_{\mathbb C,+})&\simeq L(F_{2N-2}).
 \end{split}
\]
The first identification carries the antipodal involution to the
simultaneous sign change of $N-1$ standard semicirculars.
\end{thm}
\begin{proof}
We first bound $Z$ at the actual input.
Since $G(q)=1-t^2$, with $a_0=q^{1/2}$ we obtain
\[
 \begin{split}
 B C_q&=I+\Phi_a-T,\\
 T[h]&=a_0'[C_q h]a_0^{-1}t^2+t^2a_0^{-1}a_0'[C_q h] .
 \end{split}
\]
Indeed $a_0'[C_q h]a_0^{-1}+a_0^{-1}a_0'[C_q h]=h$ by differentiation
of $a_0^2=q$. The harmonic norm bounds for $T$ and $T^*$ are at most
$1.088(4.009)/(0.9165 N)<0.075$ by the square root series.
Multiplying the equation for $Z$ in Lemma~\ref{angularscore} by
$C_q$ gives
\[
 (I+\Phi_a-T^*)Z= (N-2)t^2-C_q D_q\Lambda .
\]
Apply $(I+\Pi)^{-1}$ as in Section~6. The bound on $\Phi_a-\Pi$
and Lemma~\ref{qbounds} give
\[
 |Z|\le\frac{4.009+1.088(5.08)}{1-0.285-0.075}<14.91.
\]

Use smooth cutoffs with derivative
between $0$ and $1$, equal to the identity on the required interval
and constant on each tail. We can keep the range within any prescribed
larger open interval by cutting off the derivative. For any such
function $\varphi$, joint spectral calculus for left and right
multiplication gives
\[
 \langle\varphi(u)-\varphi(v),u-v\rangle_2
 \ge\|\varphi(u)-\varphi(v)\|_2^2 .
\]
In particular these cutoffs have $L^2$ Lipschitz constant one.

Now allow any self-adjoint $t$ of norm at most $2.01/\sqrt N$.
Take a cutoff fixing $|q-1|\le5.31/N$ in the scalar variable with
range within $5.34/N$ of $1$. Iterate from $1$ the map
\[
 q\ \to\ {\rm cutoff}\left(q-\frac12(G(q)-1+t^2)\right).
\]
By Lemma~\ref{qbounds} this contracts in $L^2$ by $1-c/2$.
The convergence is uniform on the indicated inputs, and the actual
$q$ is recovered by uniqueness. This proves the generation assertion
in Lemma~\ref{secondscaling}. The input Lipschitz constant of every
iterate and the limit is at most $4.02/(c\sqrt N)$.

Put $H_t=(N-2)C_q^{-1}(t^2)-D_q\Lambda$. Use a cutoff $\varphi$ fixing
$[-14.91,14.91]$ with range in $[-15,15]$ and iterate from zero
\[
 Z\ \to\ \varphi\left(Z-\frac12(B^*Z-H_t)\right).
\]
This contracts by $1-c/2$ as well, and again fixes the actual
solution. For $2$ inputs write $\Delta$ for the first value minus
the second. We have
\[
 \|\Delta H_t-(\Delta B^*)Z_2-(N-2)\Delta(t^2)\|_2
 \le 7.3\sqrt N\,\|\Delta t\|_2 .
\]
Indeed after division by $\sqrt N$ the Lipschitz bound is at most
\[
 \frac{4.02(0.0835)}{0.9165}
 +\frac{4.02}{64c}\left(\frac{4.05}{0.9165^2}+13.8+2.28(15)\right)<7.3 .
\]
The first term comes from $(C_q^{-1}-I)\Delta(t^2)$.
The others come from varying $q$ in the inverse square roots,
the gradient and $B^*Z_2$, respectively. These estimates also
hold for finite iterates of $q$ and any $\|Z_2\|\le15$. In particular
the approximations to $Z$ have a common input Lipschitz bound
$(4.02+7.3)\sqrt N/c$. Iterating first for $q$ and then for $Z$
gives uniform $L^2$ convergence by the same contraction estimates.

At the fixed points the cutoff inequality yields
\[
 \langle\Delta Z,\Delta H_t-(\Delta B^*)Z_2\rangle_2
 \ge\langle\Delta Z,B_1^*\Delta Z\rangle_2\ge c\|\Delta Z\|_2^2 .
\]
Thus completing the square gives
\[
 \begin{split}
 \langle\Delta(tZ+Z t),\Delta t\rangle_2
 &=\tau((Z_1+Z_2)(\Delta t)^2)+\langle\Delta Z,\Delta(t^2)\rangle_2\\
 &\ge-\left(30+\frac{7.3^2 N}{4c(N-2)}\right)\|\Delta t\|_2^2 .
 \end{split}
\]
The loss is at most $30+7.3^2\cdot64/(4c\cdot62)<59$ for $N\ge64$.
Since $N-2\ge62$, the map
$K_0(t)=(N-2)t+tZ+Z t$ has the required lower bound on this interval.

For an arbitrary input $z$ take $t$ to be an odd cutoff of $z$
fixing $[-2.002/\sqrt N,2.002/\sqrt N]$ with range within
$[-2.01/\sqrt N,2.01/\sqrt N]$. This fixes the actual last
coordinate by Section~6. Extend by $K(z)=K_0(t)+A(z-t)$ as in
Lemma~\ref{monotone}. The cutoff inequality gives
$\langle\Delta t,\Delta(z-t)\rangle_2\ge0$, so a sufficiently large
$A$ works. Each finite approximation is smooth and admits approximation
on operator norm balls with its first derivative by trace polynomials
over $W^*(y)$. Indeed the square root and inverse series converge on
the cutoff ranges. In the gradient one truncates the absolutely
convergent tensor series and takes partial traces. For the smooth
cutoffs use Fourier approximation as in Section~4.

Under simultaneous negation of $y,t$, the functions $q,Z$ are even
and $K$ is odd. Theorem~\ref{transport} with $\sigma=-1$ therefore
gives an odd semicircular free from $W^*(y)$.
In its abelian algebra choose an odd Haar generator by identifying
the two halves of its law with opposite semicircles. The first coordinate $y_1$ has no atom at zero \cite{bcz}.
Multiplying the Haar unitary on the left by $sgn(y_1)$ gives an even Haar generator free from
$W^*(y)$ and generating the same extension. We have therefore proved
\[
 L^\infty(S^{N-1}_{\mathbb R,+})
 \simeq L^\infty(S^{N-2}_{\mathbb R,+})*L(\mathbb Z)
\]
with the antipodal involution on the first component and the identity
on the second. We use only the first isomorphism of Theorem~\ref{complex}
in dimension $N-1\ge63$, for which the hand estimate of Section~2
suffices. The resulting algebra is $L(F_{N-1})$ and the involution
becomes simultaneous negation of $N-1$ semicirculars,
equivalently of free Haar generators. Its fixed algebra is the group
algebra of the even subgroup of $F_{N-1}$, of rank $2N-3$.
The complex assertion follows by adjoining a free Haar unitary
as in \cite{zoo}. This gives all three ranks without identifying
free group factors of different ranks.
\end{proof}

\section{Free entropy dimension}

We use the microstates approach to free entropy developed by
Voiculescu \cite{ventropy,voiculescu,vthree}. The idea is to count
how many matrices of size $k$ are needed to approximate the given
moments, with the dimension $k^2$ of the self-adjoint matrices
as unit. For a complex family we take real and imaginary parts.

Write
$\mathcal K_\epsilon(X)$ for the infimum over moment orders and
positive tolerances of the upper limit as matrix size $k\to\infty$
of $k^{-2}\log K_\epsilon$ of the microstate sets. We use a fixed
operator norm cutoff larger than the norms, normalized matrix $L^2$
distance in each coordinate and the Euclidean sum over coordinates.
Here $K_\epsilon$ counts covering balls. By Jung's formula \cite{pack},
\[
 \delta_0(X)=\limsup_{\epsilon\downarrow0}
 \frac{\mathcal K_\epsilon(X)}{|\log\epsilon|}.
\]
Packing numbers give the same answer, since a maximal separated set
is a net and a ball of half the separation contains at most one point.

For orientation, Jung \cite{junghyp} obtained dimension one for
generators of diffuse hyperfinite algebras. Packing estimates also
enter the computation for $DT$-operators by Dykema, Jung and
Shlyakhtenko \cite{djs}. For lower bounds via free stochastic
equations see Shlyakhtenko \cite{shlylower}. Here we will obtain
one dimension by conjugation and a second one by left multiplication.

\begin{thm}\label{unitary}
For every $N\ge2$ and the fundamental matrix $v$ of $U_N^+$,
\[
 \delta_0((v_{ij})_{ij})=2.
\]
Here all $N^2$ entries are taken together.
\end{thm}
\begin{proof}
For the upper bound and the expectation of equality see Brannan,
Elzinga, Harris and Yamashita \cite{behy}. For the lower bound write $v_{ij}=w b_{ij}$ with
$b_{ij}=sgn(u_{11})u_{ij}$, $u$ the free orthogonal matrix, and $w$
a free Haar unitary free from $b$ \cite{zoo}. The real and imaginary
parts of $b$ have matricial microstates since $L^\infty(O_N^+)$ embeds
in a tracial matrix ultraproduct by Chirvasitu \cite{chir}. We use
\[
 b_{11}^* b_{11}=u_{11}^2,\qquad
 \sum_{ij} b_{ij}b_{ij}^*=N1.
\]
The first element has diffuse law by \cite{bcz}.

Choose bounded models $B^{(k)}$ converging in moments to $b$ along
a sequence of sizes. We can arrange the second equality exactly.
View $B/\sqrt N$ as one block row and replace it by a coisometry
using singular value decomposition. This changes each entry by $o(1)$ in
$L^2$ since $BB^*/N\to1$ in $L^2$. The new entries have bounded
norms, so this preserves moment convergence. Put $D_k=B_{11}^*B_{11}$.
For any simultaneous conjugate $B'=V B V^*$, Haar unitaries $W$ giving
$W B'$ in any prescribed microstate neighborhood of $v$ have measure
at least $1/2$ for all sufficiently large $k$. This is asymptotic
freeness in the sense of Voiculescu \cite{vmatrix,vstrong}, uniform
here by conjugation invariance. Use a
cutoff above $\sqrt N$.

We record why conjugating $D_k$ supplies one full dimension along
this very sequence of sizes. For any fixed integer $l\ge2$ divide the
limiting diffuse law into $l$ successive intervals of equal mass.
Shrink the intervals to disjoint compact sets separated by a gap
$g_l>0$, discarding total mass less than $1/l$. Take interval endpoints
of measure zero. In an eigenbasis of $D_k$ the dimension of the real
space of Hermitian matrices $H$ supported between distinct retained
blocks is
\[
 d_k=\Big(\sum_j n_j\Big)^2-\sum_j n_j^2,\qquad
 \liminf_k d_k/k^2\ge(1-1/l)^2-1/l ,
\]
where $n_j$ count the retained eigenvalues. On this space
$\|[H,D_k]\|_2\ge g_l\|H\|_2$.
On a fixed sufficiently small operator norm ball of radius $c_l$
the map $H\to e^{iH}D_k e^{-iH}$ is bounded below in distance
by $(g_l/2)\|H-H'\|_2$. Indeed, after subtracting the linear term
the Lipschitz bound is $O(c_l\|D_k\|)$ by the exponential series.

For clarity, this operator norm ball contains an $\epsilon$-packing
in normalized $L^2$ of size at least $(c'_l/\epsilon)^{d_k}$
for large fixed $l$ and small $\epsilon$. Project a standard GUE onto
the indicated blocks. Its operator norm is at most twice that of the
original matrix, by compression and subtraction of the block diagonal,
and is bounded with probability at least $1/2$ uniformly for large $k$.
After scaling into the given radius with that probability, the law is
an isotropic Gaussian in dimension $d_k$ with coordinate standard
deviation a constant times $1/k$ in normalized $L^2$. The density
bound times the volume of an $\epsilon$-ball is at most
$(C_l\epsilon)^{d_k}$ since $d_k$ is comparable to $k^2$.
A maximal packing covers the ball. This proves the required count.

Unitaries in a set of Haar measure at least $1/2$ likewise supply
at least $(c/\epsilon)^{k^2}$ separated choices. In fact the same
Gaussian estimate on the full Hermitian space and the exponential
map near zero first give a packing of the whole group. By translation
invariance the disjoint half-radius balls have equal Haar mass, so the
same estimate up to absolute constants holds in any set of half measure.

Choose $V$ from the orbit packing, then the admissible $W$ separately
for each $V$. Different orbit centers remain separated since the
Lipschitz map $X\to X_{11}^* X_{11}$ recovers $V D_k V^*$.
At the same center the distance is exactly $\sqrt N\|W-W'\|_2$ by
the block row identity. The two packing counts therefore multiply,
with constants independent of the requested moment conditions.
Taking the limits gives at least $1+(1-1/l)^2-1/l$ and letting
$l\to\infty$ finishes the proof.
\end{proof}

For the real and complex sphere coordinates the corresponding upper bounds are
\[
 \delta_0(x)\le N-1,\qquad \delta_0(y)\le2N-2 .
\]
The first is in \cite{zoo}. For the second let $J$ be the derivative in
real and imaginary coordinates of the two relations
$\sum_i y_i^*y_i=\sum_i y_i y_i^*=1$. Then
\[
 JJ^*=4\begin{pmatrix}1&K\\K^*&1\end{pmatrix},\qquad
 K=\sum_i y_i^*\otimes y_i^{opp}
   =T(z^*\otimes z^{opp}),\qquad T=\sum_i x_i\otimes x_i^{opp}.
\]
Indeed the two formal columns per letter, for $y_i,y_i^*$, are
$(y_i^*\otimes1,1\otimes(y_i^*)^{opp})^t$ and
$(1\otimes y_i^{opp},y_i\otimes1)^t$. Passing to real and imaginary
parts multiplies the product by two. Diagonal unitary conjugation
and a scalar rotation give the blocks $4(1\pm T)$. Both are injective
and of determinant class since
\[
 1\pm T=\frac12\sum_i(x_i\otimes1\pm1\otimes x_i^{opp})^2
 \ \ge\ \frac12(x_1\otimes1\pm1\otimes x_1^{opp})^2 .
\]
The logarithm on the right is integrable by the bounded coordinate
density \cite{bcz}. Apply logarithmic monotonicity with a positive
regularization and then the rank bound
of Jung and Brannan-Vergnioux \cite{bv,rank}.

For $N\ge32$ the matching lower bounds already follow from the
bounded scaling. The $N$ semicirculars are products $s_i=A x_i A$
with $A=N^{1/4}r^{1/2}$ in their algebra. The complex version is
\[
 c_i=z s_i=(z A z^*)y_i A .
\]
The $c_i$ form a free circular system. Indeed apply the semicircular
Wick rule over $W^*(z)$ to a word in $zs_i,s_i z^*$. At an innermost
pair equal orientations give a factor $\tau(z^{\pm1})=0$ and opposite
orientations give $\delta_{ij}1$ after including the outside phases
of that pair. This leaves precisely the circular Wick rule.
Both multipliers lie in $W^*(c)$ by evenness of $A$, since
$c_i^*c_j=s_i s_j$ and $c_i c_j^*=z s_i s_j z^*$.
Thus covering the sphere coordinates and one or two bounded self-adjoint
multipliers covers arbitrarily good models of the Gaussian family,
at a constant multiple of the scale. This costs one or two dimensions.
In the next $2$ sections we give the estimates needed when no common
operator norm bound on the multipliers is available.

\section{Regularization and spectral bounds}\label{smalln}

We now remove the bounded scaling hypothesis from the entropy argument.
Let $s_1,\ldots,s_N$ be standard free semicircular variables, and put
$M=W^*(s_1,\ldots,s_N)$. We use $\|b\|_2^2=\tau(b^*b)$, with the
normalized trace also for matrices. Our first estimate concerns
rectangular corners of Gaussian matrices. For background on the
probabilistic estimates used with such models see Guionnet \cite{guionnet}.

\begin{lem}\label{flagexpansion}
Let $N\ge3$, $a=11/10$ and $t_0=1/(1+a)$. There is a constant
$c\in(0,1)$ such that for any projections $p_1\le p_2$ in $M$ with
$\tau(p_1)=t\le t_0$ and $\tau(p_2)=1-at$ we have
\[
 \sum_i\|p_2 s_i p_1\|_2^2\ge ct.
\]
The constant depends only on $N$.
\end{lem}
\begin{proof}
Let $S_i$ be independent GUE matrices of size $k$. Their individual density is proportional to $\exp(-k\,Tr(S_i^2)/2)$, with $Tr$
unnormalized. Fix $p_1\le p_2$ of ranks $l,k-j$ and put $t=l/k$,
$b=j/k$, with $l\ge1$, $b\le at$ and $b+t\le1$. For the moment
also assume $t\le t_0$. By unitary invariance we may take the
projections diagonal. For each matrix the corner $p_2S_i p_1$ uses a
Hermitian $l$ by $l$ block and a rectangular $(k-j-l)$ by $l$ block.
Thus $2k^2\sum_i\|p_2 S_i p_1\|_2^2$ dominates a chi-square variable
of $r k^2$ degrees of freedom, where
\[
 r=N\big[t^2+2(1-b-t)t\big].
\]
Indeed the Hermitian block has weight $2$ and the rectangular block
weight $1$ in this comparison. Since $r\ge t$, the probability
that the sum of squares is below $u^2t$ is at most $(Cu)^{r k^2}$,
by the Gaussian density bound on a Euclidean ball.

The pairs $(p_1,1-p_2)$ admit operator norm $u$-nets of size at most
$(C/u)^{d k^2}$, where
\[
 d=2\big[t(1-t)+b(1-t-b)\big].
\]
To see this, fix a rank $l$ projection $p_0$. Every projection of
that rank is $U p_0 U^*$ with $U=e^{iH}$, where $H$ is Hermitian,
off diagonal for $p_0$, and $\|H\|\le\pi/2$. This follows by the
singular value decomposition of the projection of one subspace onto
the other, rotating in the resulting principal planes. The parameter
ball has real dimension $2l(k-l)$. The same construction for a rank
$j$ projection in $1-p_0$ uses $2j(k-l-j)$ parameters. Conjugate
the resulting pair by the first unitary. The maps are uniformly
Lipschitz in operator norm by the exponential difference formula,
so the ordinary volume estimate in each normed space proves the bound.

For $N\ge3$ the difference satisfies
\[
 r-d\ge 4t-t^2-4bt-2b+2b^2
       \ge 1.8t-2.98t^2\ge t/3.
\]
The middle inequality uses that the preceding expression decreases
in $b$ for $0\le b\le at$. On $\max_i\|S_i\|\le 3$, moving the
pair by $u$ changes the square root of the sum by at most
$C(N) u\sqrt t$. Indeed the term from changing $p_2$ acts on $p_1$, and
the difference of the two projections of rank $l$ has rank at most $2l$.
The union bound over the net, with $u$ a sufficiently small fixed
constant depending on $N$, now bounds the probability of failure
of the desired estimate on this event by $\exp(-t k^2)$ for each
pair of ranks. Here both $d$ and $r$ are at most $C(N) t$.
Summing over the ranks gives at most $k^2 e^{-k}$.

By the Gaussian matrix limit of Voiculescu \cite{vmatrix}, see
also Mingo and Speicher \cite{voi}, we can therefore choose uniformly
bounded matrix models converging in moments to $s$, satisfying
all the indicated estimates. They embed $M$ trace preservingly
in the tracial matrix ultraproduct. Lift $p_1$ and $1-p_2$ to orthogonal
projections there, using spectral cutoffs first for $p_1$ and then
in its complement. Writing $[\,\cdot\,]$ for the integer part,
adjust their ranks to $l=[tk]$ and $j=[al]$, respectively. These changes
cost $o(1)$ in $L^2$ along the ultrafilter. The matrix estimate
passes to the limit.
\end{proof}

The estimate for nested projections will control the two tails of
the logarithm of the normalizing operator simultaneously.

\begin{prop}\label{regularizedscale}
For $N\ge3$ and $0<\lambda\le1$ there is a positive invertible
$B=B_\lambda\in C^*(s_i s_j\mid i,j\le N)$ such that
\[
 B^{-1}=\lambda 1+\sum_i s_i B s_i,\qquad
 \sup_{0<\lambda\le1}\tau(|\log B_\lambda|)<\infty.
\]
As $\lambda\downarrow0$, the variables $X_i=B^{1/2}s_i B^{1/2}$
converge in moments to the real sphere coordinates $x_i$.
\end{prop}
\begin{proof}
Put $\Phi(b)=\sum_i s_i b s_i$. The map
$T(b)=(\lambda 1+\Phi(b))^{-1}$ preserves the interval
$[m1,\lambda^{-1}1]$ for $m=(\lambda+\lambda^{-1}\|\Phi\|)^{-1}$.
On this interval use the metric given by the least $\alpha\ge0$ with
$e^{-\alpha}b\le b'\le e^\alpha b$. It is complete since on this interval
its Cauchy sequences are exactly the norm Cauchy sequences.
Inversion preserves the metric. Put
$\rho=\lambda^{-1}\|\Phi\|/(\lambda+\lambda^{-1}\|\Phi\|)<1$.
Then
\[
 \lambda 1+\Phi(b')\le
 (1+\rho(e^\alpha-1))(\lambda 1+\Phi(b)),
\]
and the reverse comparison holds on interchanging the inputs.
The ratio $\log(1+\rho(e^\alpha-1))/\alpha$ has supremum strictly less than
$1$ on the bounded distance interval, by continuity at $0$. Thus
iteration from $1$ converges in norm to $B$. Each iterate is even
and invariant under $O_N^+$, since $\Phi$ preserves invariant
elements by orthogonality and the free semicircular law is invariant
by the noncrossing Wick formula. In particular $X$ has invariant law.

Write $H=\log B$. By the fixed point equation
\[
 K=\sum_i X_i^2=1-\lambda B\le1.
\]
The following scalar function is convex,
\[
 f(v)=\sum_i\tau(s_i e^{vH}s_i e^{vH})+2\lambda\tau(e^{vH})
       -2v\tau(H).
\]
Indeed the first summands are integrals of $e^{v(u+w)}$ against
the joint spectral measures of left and right multiplication by
$H$ at $s_i$. We have $f'(1)=2\tau(H(K+\lambda B-1))=0$.
Hence $-2\tau(H)\le f(1)\le f(0)=N+2\lambda$.

Let $h$ denote the decreasing rearrangement of $H$ on $(0,1)$.
For $0<t<t_0$ choose nested upper spectral cuts $p_1\le p_2$ of
traces $t,1-at$, splitting eigenprojections when needed. This is
possible in the diffuse factor $M$. On these cuts $B$ is bounded
below by $e^{h(t)}$ and $e^{h(1-at)}$, respectively, for almost
every $t$. Lemma~\ref{flagexpansion} gives
\[
 t\ge\tau(p_1K)\ge\sum_i\|p_2 X_i p_1\|_2^2
   \ge e^{h(t)+h(1-at)}ct .
\]
Put $\beta=\log(1/c)$. Since $h(1-at)\le h(t)$, we obtain
\[
 h(t)+a h(1-at)\le a\beta-(a-1)\max(h(t),0).
\]
The integral of the left hand side from $0$ to $t_0$ is
$\tau(H)$. Its lower bound therefore bounds the integral of the
positive part of $h$ on $(0,t_0)$ from above, and by monotonicity
on all of $(0,1)$. The same lower bound on $\tau(H)$ now gives
the assertion about $\tau(|H|)$.

In particular $\lambda B$ tends to zero in measure, hence in
$L^2$ since it is a contraction. Any limiting law of the contractions
$X_i$ is invariant and satisfies the sphere relation. The uniqueness
of the invariant state gives the claimed convergence.
\end{proof}

\section{Sphere entropy and embeddings}

We return to the canonical rows $x,y$ of the free orthogonal and
unitary matrices. The multipliers from Section~10 are bounded at
each fixed regularization parameter.

\begin{thm}\label{alldimensions}
For every $N\ge3$ the canonical rows of the two free spheres
satisfy
\[
 \delta_0(x_1,\ldots,x_N)=N-1,\qquad
 \delta_0(y_1,\ldots,y_N)=2N-2 .
\]
In each case this attains the upper bound given by the sphere relations.
\end{thm}
\begin{proof}
We detail how to use the preceding estimate in the microstate
covering argument. Write $A=B^{-1/2}$, so $s_i=A X_i A$. In the
complex case take a free Haar unitary $z$ free from $s$ and put
\[
 c_i=z s_i,\qquad Y_i=z X_i,\qquad
 c_i=(z A z^*)Y_i A.
\]
As in the bounded case, the $c_i$ form a free circular system,
and $Y$ converges in moments to $y$ by free complexification.
The two multipliers belong to $W^*(c)$ since
$c_i^*c_j=s_i s_j$ and $c_i c_j^*=z s_i s_j z^*$.
Thus in either case the whole factorization lives in the algebra
of the original family $g=s$ or $c$. Denote the limiting sphere row
by $w=x$ or $y$ and the number of self-adjoint multipliers by $m=1$
or $2$, respectively.

Fix $0<\eta<1/8$. The logarithmic estimate gives $R>1$ independent
of $\lambda$ such that $\tau(1_{(R,\infty)}(A))<\eta$.
Fix a covering scale $0<\varepsilon<1$ and any finite moment
conditions of positive tolerance for $w$. First take $\lambda$
so small that the corresponding contractions $X$ or $Y$ satisfy
these conditions with room to spare. All sufficiently accurate
microstates $G$ of $g$ with a fixed norm cutoff lift to joint
microstates of the factorization with the following properties.
The middle row $W$ meets the prescribed conditions with norm cutoff
$2$, the product approximates $G$ within $\varepsilon$ in the joint
$L^2$ norm, and each self-adjoint multiplier has at most $2\eta k$
singular values above $2R$. To see this, approximate the extra
variables by polynomials in $g,g^*$ in $L^2$ with bounded norms,
using continuous cutoffs on matrix evaluation to enforce these
bounds. For fixed $\lambda$ the multiplier bounds are finite and
can depend on $\lambda$. Continuous cutoffs are approximable by
polynomials on the bounded evaluation intervals. For the tail
test use a continuous majorant of $1_{\{|t|>2R\}}$ vanishing on
$[-R,R]$. This proves the lifting assertion by taking the joint
tolerances sufficiently small.

Delete the spectral parts above $2R$ in absolute value from each
matrix multiplier. Write $P_i$ for the products with the cut
multipliers. Each original product differs from $P_i$ by a matrix
of rank at most $4\eta k$, by changing its two sides successively.
We can take these errors to have norm at most $C_R$, independent
of $\lambda$, while still approximating $G$ within $\varepsilon$.
Indeed $G_i-P_i$ has this norm bound, and projecting the error onto
the operator norm ball in Hilbert-Schmidt distance clips its
singular values, preserves the rank bound and cannot increase the
distance to $G_i-P_i$.

The cut multipliers cost at most $(C_R/\varepsilon)^{m k^2}$
net points by the real dimension of the self-adjoint matrices.
Each error matrix of rank at most $l=[4\eta k]$
is a product of two rectangular matrices of sizes $k$ by $l$ and
$l$ by $k$, with norms at most $\sqrt{C_R}$ by singular value
decomposition. Operator norm nets on these balls cost together
at most $(C_R'/\varepsilon)^{4kl}$ points. The product maps
with the cut multipliers are Lipschitz on the indicated balls.
Consequently, in the normalized logarithmic covering notation,
\[
 \mathcal K_{C_{R,N}\varepsilon}(g)
 \le \mathcal K_\varepsilon(w)
     +(m+16N\eta)\log(C_{R,N}/\varepsilon).
\]
Indeed the count holds for every choice of target moments and
tolerances, with the input conditions allowed to depend on these
choices and on $\varepsilon$. All covering constants are independent
of these choices. Divide by $|\log\varepsilon|$, take the upper
limit as $\varepsilon\downarrow0$ and then let $\eta\downarrow0$.
Since $\delta_0(s)=N$ and $\delta_0(c)=2N$ by Voiculescu \cite{voiculescu},
we obtain the lower bounds. The upper bounds were proved in Section~9.
\end{proof}

The real formula has the following consequence for the inclusion
of the projective space.

\begin{cor}
For every $N\ge3$ the factors $L^\infty(S^{N-1}_{\mathbb R,+})$ and $L^\infty(P^{N-1}_+)$ fail strong $1$-boundedness.
\end{cor}
\begin{proof}
A strongly $1$-bounded algebra has $\delta_0\le 1$ on every finite
self-adjoint generating family by Jung \cite{jung}. This excludes the real sphere algebra.
The projective subalgebra has index $2$ by \cite{zoo}. Hence
the finite index theorem of Brannan, Elzinga, Harris and Yamashita
\cite{behy} excludes the projective algebra as well.
\end{proof}

This gives an example of a subfactor of a strongly $1$-bounded
factor which fails strong $1$-boundedness. Indeed the first row
gives the inclusion
\[
 L^\infty(S^{N-1}_{\mathbb R,+})\subset L^\infty(O_N^+),
\]
and the ambient factor is strongly $1$-bounded by Brannan and
Vergnioux \cite{bv}. The inclusion has infinite index
\cite{zoo}, so the finite index theorem does not apply.
For $N\ge64$ the row algebra is even a free group factor by
Theorem~\ref{realconclusion}.

Moment convergence was enough for the entropy calculation. To obtain
an embedding we prove convergence in the original Gaussian algebra.

\begin{thm}\label{sphereembedding}
For $N\ge3$ the real and complex free sphere algebras embed trace
preservingly in free group factors. In fact $B_\lambda$ converges in
measure in $M$ to a positive invertible affiliated operator $B_0$,
and the contractions $B_\lambda^{1/2}s_iB_\lambda^{1/2}$ converge
in $L^2(M)$ to a copy of the real sphere coordinates.
\end{thm}
\begin{proof}
On the bounded positive invertibles put
\[
 \mathcal E(B)=\sum_i\tau(s_i B s_i B)-2\tau(\log B).
\]
For two such operators $B,C$ put $D=B^{-1/2}CB^{-1/2}$ and
$G_v=B^{1/2}D^v B^{1/2}$. The function
$\mathcal E(G_v)+2\lambda\tau(G_v)$ is convex. Indeed, writing
$X_i=B^{1/2}s_i B^{1/2}$, its quadratic terms are
$\tau(X_iD^v X_i D^v)$ as in Proposition~\ref{regularizedscale},
and $\tau(\log G_v)=\tau(\log B)+v\tau(\log D)$, by the tracial
derivative $\tau(G_v^{-1}G_v')$. At $B=B_\lambda$ the derivative
at $v=0$ vanishes by the scaling equation. Thus $B_\lambda$
minimizes $\mathcal E+2\lambda\tau$ globally. Comparing with every fixed
competitor and using the logarithmic bound gives
\[
 \mathcal E(B_\lambda)\longrightarrow\inf \mathcal E> -\infty.
\]
Take $B=B_\lambda$, $C=B_\mu$. The midpoint identity reads
\[
 \sum_i\|X_i-D^{1/2}X_iD^{1/2}\|_2^2
  = \mathcal E(B)+\mathcal E(C)-2\mathcal E(G_{1/2})\longrightarrow0
\]
as $\lambda,\mu\downarrow0$, with $G_{1/2}$ here denoting the
midpoint of the path. Since $D^{1/2}B^{1/2}=U C^{1/2}$ for a
unitary $U$, this already gives convergence modulo simultaneous
unitary conjugation.

We show that the conjugations can be omitted. Fix $1<a'<a$ and
$\eta>0$. Uniformly for $p_1\le p_2$ with $\tau(p_1)\ge\eta$ and
$1-\tau(p_2)\le a'\tau(p_1)$, the sum $\sum_i\|p_2X_i p_1\|_2^2$ is
bounded below by a strictly positive constant independent of
$\lambda$. Indeed choose $m>0$ with $e=1_{[m,\infty)}(B)$
satisfying
\[
 \tau(1-e)<\min\left(\frac\eta2,\frac{(a-a')\eta}{1+a}\right)
\]
by the uniform logarithmic bound. Intersect $p_1,p_2$ with $e$ and
take the range projections $P,Q$ of $B^{1/2}(p_1\wedge e)$ and
$B^{1/2}(p_2\wedge e)$. They are nested, $\tau(P)\ge\eta/2$
and $1-\tau(Q)\le a\tau(P)$. The two operators have nonzero
singular values bounded below by $\sqrt m$. Compressing first to
the intersections and then using their polar decompositions gives
\[
 \sum_i\|p_2X_i p_1\|_2^2\ge m^2\sum_i\|Q s_i P\|_2^2
 \ge m^2 c\min(\tau(P),t_0).
\]
For the last inequality apply Lemma~\ref{flagexpansion} after
shrinking $Q$ to trace $1-a\tau(P)$ if $\tau(P)\le t_0$, and
otherwise shrinking both projections to a common subprojection of
$P$ of trace $t_0$.

For $r>0$ put $p_1=1_{[r,\infty)}(\log D)$ and
$p_2=1_{(-r/2,\infty)}(\log D)$. On this corner the multiplier
$T\to D^{1/2}TD^{1/2}$ on $L^2(M)$ is at least $e^{r/4}$,
so the midpoint identity gives $\sum_i\|p_2X_i p_1\|_2^2\to0$.
The same conclusion holds with $-\log D$ in place of $\log D$,
since the multiplier is then at most $e^{-r/4}$ on the new corner.
Write
\[
 b_\pm(r)=\limsup_{\lambda,\mu\downarrow0}
 \tau(1_{[r,\infty)}(\pm\log D)).
\]
By the uniform lower bound, along any sequence realizing a positive
$b_+(r)$ we eventually have $1-\tau(p_2)>a'\tau(p_1)$. Hence
$b_-(r/2)\ge a'b_+(r)$, and likewise with the signs exchanged.
Iteration forces both functions to vanish since $a'>1$.

Thus $D\to1$ in measure. The factors $B^{1/2}$ are uniformly
bounded in measure by Proposition~\ref{regularizedscale}, so
$C-B=B^{1/2}(D-1)B^{1/2}\to0$ in measure. Completeness of the
algebra of affiliated operators in the measure topology gives a
positive limit $B_0$. The same logarithmic bound keeps the inverses
bounded in measure, hence $B_0$ has zero kernel. By continuity of
products and positive square roots in measure, the $X_i$ converge
in measure, thus in $L^2$ by their uniform norm bounds. Their limit
has the required law by Proposition~\ref{regularizedscale}. Adjoining
a free Haar unitary in $M*L(\mathbb Z)$ and multiplying this row
on the left gives the complex sphere embedding.
\end{proof}

\section{Lengths of unitary coordinates}

The construction in Section~1 uses Wick series with exponential
decay in the degree. We now consider a different measure of length,
arising from a free product of $2$ algebras. For the full unitary
matrix even a first moment condition on this length is too restrictive.

Consider a tracial free product $M=M_1*M_2$, with $M_1,M_2$ amenable, and
let $P_k$ be the orthogonal projection onto the words of length $k$ in
$L^2(M)$. Here we count alternating centered letters from the $2$ algebras,
with $P_0$ the projection onto the scalars. We will use the quantity
\[
 \mathcal L(x)=\sum_{k\ge 1}k\|P_k x\|_2^2.
\]
For instance, in $L(F_2)=L(\mathbb Z)*L(\mathbb Z)$ this is the sum of
$|\widehat x(g)|^2$ times the number of syllables of $g$. Thus $a^m b^n a^p$
has length $3$ for all nonzero $m,n,p$, where $a,b$ are the free generators.
More generally any product of $l$ bounded functions of $a$ or $b$
has $P_k x=0$ for $k>l$. This follows by successively subtracting
the trace of each factor and combining neighboring letters from the
same algebra. Thus a bound on the number of alternations gives
finite $\mathcal L$ without any regularity assumption on the functions.

\begin{lem}
The elements $x\in M$ with $\mathcal L(x)<\infty$ form a unital $*$-algebra,
closed under inversion in $M$. On this algebra we have a derivation $\delta$
into a multiple of the coarse $M$-bimodule, satisfying
\[
 \|\delta(x)\|^2=\frac{2\pi^2}{3}\mathcal L(x).
\]
For every nonamenable subfactor $Q\subset M$ the quantity $\mathcal L$ is unbounded
on the unitary group of $Q$.
\end{lem}
\begin{proof}
Use the free malleable deformation $\theta_t$ of Ioana, Peterson and Popa \cite{ipp}
on $\widetilde M=M*L(F_2)$, as presented by Vaes \cite{vaes}. This fixes
$L(F_2)$ and conjugates the $2$ components of $M$ by the powers at time $t$
of the $2$ free generators in the added algebra, using arguments in $[-\pi,\pi]$.
With $\rho_t=(\sin(\pi t)/(\pi t))^2$ we have
\[
 \begin{split}
 \|\theta_t(x)-x\|_2^2&=2\sum_{k\ge 1}(1-\rho_t^k)\|P_k x\|_2^2,\\
 \|E_M\theta_t(x)\|_2^2&=\sum_{k\ge 0}\rho_t^{2k}\|P_k x\|_2^2.
 \end{split}
\]
The spectral theorem for the unitary group on $L^2(\widetilde M)$
identifies the domain of its generator with the vectors for which the
difference quotients are bounded near $0$. Since
$(1-\rho_t^k)/t^2\to k\pi^2/3$ and $1-\rho_t^k\le k(1-\rho_t)$,
the first formula gives the asserted domain and norm for
$\delta(x)=\frac{d}{dt}\theta_t(x)|_{t=0}$. The product and inverse rules
follow by taking difference quotients, using strong $*$-convergence of
the bounded factors. On finite words the derivative inserts a centered
letter from the added algebra, so $E_M\delta(x)=0$. This extends to the
domain by truncating the length expansion and approximating at each fixed
length. Grouping reduced words from their first to their last added letter
identifies $L^2(\widetilde M)\ominus L^2(M)$ with a sum of copies of
$L^2(M)\otimes L^2(M)$, with the left and right actions on separate legs.

If $\mathcal L(u)$ were bounded on the unitaries of $Q$, the second formula and
$1-\rho_t^{2k}\le 2k(1-\rho_t)$ would give $\|E_M\theta_t(u)\|_2\ge 1/2$
for all these unitaries at some fixed $t>0$. By the intertwining criterion of Ioana, Peterson and Popa
\cite{ipp} in the form given by Vaes \cite{vaes},
either $Q$ intertwines into the scalars or its normalizer algebra intertwines
into one of the $M_i$. Both are impossible, since in either case $Q$ has
a nonzero intertwining into an amenable algebra. Indeed one can restrict
the finite right module to $Q$, giving a faithful normal representation of
the factor $Q$ inside a finite matrix amplification of an amenable algebra.
\end{proof}

We next use the vanishing of the first $L^2$-Betti number computed
by Kyed and Raum \cite{kyed}.

\begin{lem}
Let $N\ge 3$ and $Q=L^\infty(PO_N^+)\subset M$. Every derivation of
$A=Pol(PO_N^+)$ into a multiple of the coarse $M$-bimodule
is inner.
\end{lem}
\begin{proof}
Write $S,\varepsilon$ for the antipode and counit, and use the notation
$\Delta(x)=\sum x_1\otimes x_2$. Given such a derivation $\delta$, put
\[
 \pi(x)\xi=\sum x_1\xi S(x_2),\qquad c(x)=\sum \delta(x_1)S(x_2).
\]
The representation $\pi$ extends normally to $Q$, since the coarse actions
extend to the spatial tensor product and $(id\otimes S)\Delta$ is normal
from $Q$ to $Q\,\bar\otimes\,Q^{opp}$ in the Kac case. Thus $\pi$ is
contained in a multiple of the left action on $L^2(Q)$. The Hopf algebra
identities give
\[
 c(xy)=\pi(x)c(y)+c(x)\varepsilon(y),\qquad \delta(x)=\sum c(x_1)x_2.
\]
By Kyed and Raum \cite{kyed} we can choose $a\in A$ with
$\varepsilon(a)=0$ invertible in $Q$, since $PO_N^+$ is the quantum
automorphism group of $M_N(\mathbb C)$ and is not coamenable. Put
$\xi=\pi(a)^{-1}c(a)$ and subtract the cocycle
$x\to\pi(x)\xi-\varepsilon(x)\xi$ from $c$.

Each component of the remaining cocycle takes values in $L^2(Q)$,
hence in the algebra $\mathcal U(Q)$ of affiliated operators, and vanishes
at $a$. By \cite{kyed} we have
\[
 \dim_Q H^1(A,\mathcal U(Q))=0.
\]
The right $Q$-module of cocycles vanishing at $a$ injects into this
cohomology, since an inner cocycle vanishing at $a$ has implementing
vector zero. A nonzero value $z$ of such a cocycle would give an evaluation
image containing $zQ$, of positive dimension by the support projection
of $|z|$. Thus every component vanishes. Substitution in the formula
for $\delta$ gives $\delta(x)=x\xi-\xi x$, as claimed.
\end{proof}

We apply the two lemmas to the projective part of the free unitary
matrix. The argument works with arbitrary amenable free components.

\begin{thm}
Let $N\ge 3$ and suppose that $L^\infty(U_N^+)$ embeds into a tracial
free product $M=M_1*M_2$ of amenable algebras. For the image $v$ of the
fundamental matrix we have
\[
 \mathcal L(v_{ij}^*v_{kl})=\infty
\]
for some $i,j,k,l$. At least $(N+2)/4$ entries of $v$ have
infinite $\mathcal L$. After almost every pair of left and right classical unitary
rotations, every entry and every squared modulus of an entry has infinite $\mathcal L$.
\end{thm}
\begin{proof}
The products in the statement generate $A=Pol(PO_N^+)$
as a $*$-algebra by Kyed and Raum \cite{kyed} and free complexification.
If all had finite $\mathcal L$, the first lemma would give a derivation on $A$,
inner by the second. Thus $\|\delta(x)\|\le 2\|\xi\|\cdot\|x\|$ on $A$.
By Kaplansky density and lower semicontinuity of $\mathcal L$ in $L^2$ this bounds
$\mathcal L$ on the unitaries of $Q=A''$, a nonamenable factor by \cite{zoo}.
This contradicts the first lemma.

Let $J$ consist of the columns containing an entry of infinite $\mathcal L$.
The algebra property gives $J\ne\emptyset$. Choose $j\in J$ with the fewest
such entries and let $I$ be their row set. With complements denoted by $c$,
put
\[
 w=v_{I,j},\quad b=v_{I^c,j},\quad B=v_{I,J^c},\quad C=v_{I^c,J^c}.
\]
All entries of $b,B,C$ have finite $\mathcal L$. Unitarity gives
\[
 BB^*w=-BC^*b,\qquad BB^*=1-v_{I,J}v_{I,J}^*.
\]
By \cite{bcz} and free complexification, $\|v_{ij}\|=2/\sqrt{N+2}$.
If $4|I|\cdot|J|<N+2$, then $\|v_{I,J}\|\le 2\sqrt{|I|\cdot|J|/(N+2)}<1$.
Inverting $BB^*$ gives finite $\mathcal L$ for the entries of $w$, a contradiction.
Here the inverse rule in the first lemma holds also for matrices by the
same difference quotients. The number of entries of infinite $\mathcal L$ is at
least $|I|\cdot|J|$, proving the bound.

Finally, for complex unit vectors $s,t$ the elements $x=s^*vt$ have
squared moduli $x^*x$ spanning all the products $v_{ij}^*v_{kl}$ by
polarization in each vector. In this finite-dimensional span the elements
of finite $\mathcal L$ form a proper linear subspace. Membership of $x^*x$ in it
therefore forces the vanishing of a nonzero real analytic function on
the product of the unit spheres, a null condition. Applying this to each
entry of a Haar pair of rotations and using the algebra property proves
the last assertion.
\end{proof}

\phantomsection\addcontentsline{toc}{section}{References}
\hypersetup{linkcolor=black,citecolor=black,urlcolor=black}

\end{document}